\documentclass[11pt,letterpaper,twoside]{article}
\usepackage[textwidth=6.20in,textheight=9.10in,centering,headheight=14pt,headsep=15pt,footskip=25pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{lmodern}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdfcreationdate={D:20270102},
 pdftitle={Power savings at the critical Sogge exponent on compact arithmetic hyperbolic manifolds},
 pdfauthor={Qian Peng and Peiwei Wu},
 pdfsubject={Spectral geometry and automorphic forms},
 pdfkeywords={Sogge exponent, Hecke eigenfunctions, arithmetic hyperbolic manifolds, triality}}
\makeatletter
\def\ps@paper{%
  \def\@oddhead{\hfil\small\scshape Power savings at the critical Sogge exponent\hfil\llap{\normalfont\small\thepage}}%
  \def\@evenhead{\rlap{\normalfont\small\thepage}\hfil\small\scshape Qian Peng and Peiwei Wu\hfil}%
  \let\@oddfoot\@empty\let\@evenfoot\@empty}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\DeclareMathOperator{\tr}{tr}
\title{\LARGE\bfseries Power savings at the critical Sogge exponent\\
 on compact arithmetic hyperbolic manifolds}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}} \and Peiwei Wu}
\date{2027-01-02}

\begin{document}
\maketitle
\vspace{-1.2em}
\begin{abstract}
For every \(n\ge4\), we prove an unconditional power saving at the critical Sogge exponent \(p_c=2(n+1)/(n-1)\) for unramified spherical Hecke--Laplace eigenfunctions on fixed compact congruence arithmetic hyperbolic \(n\)-manifolds of all arithmetic types, including forms defined by orthogonal involutions and trialitarian forms of type \(D_4\) in dimension seven, without assuming the Ramanujan conjecture or quasi-splitness.
At frequency \(\nu\), the \(L^{p_c}\) norm of an \(L^2\)-normalized eigenfunction is \(O_M(\nu^{1/p_c-\delta_n})\), with an explicit positive exponent independent of the degree of the defining field.
The proof controls concentration near both geodesics and points.
For orthogonal involutions, a signed incidence estimate on the graph of self-dual lattices bounds the mass that can remain at a fixed denominator.
In the trialitarian case we restrict even Hecke kernels to a stabilizer orbit and estimate their variance.
A tube estimate then controls trajectories meeting two separated balls and yields a pointwise saving.
We combine the two bounds by separating nearly parallel and transverse products in a bilinear estimate.
The conclusion extends to unit spectral clusters with prescribed Hecke data.
We also give a complementary argument for compact congruence quaternion three-manifolds.
\end{abstract}

\section{Introduction}\label{sec1}

Two different concentration phenomena give the same exponent in
Sogge's spectral cluster bound~\cite{S}. On the round sphere at frequency \(\nu\),
a zonal harmonic attains the upper branch through its peak on a ball
of radius \(\nu^{-1}\), while a highest weight harmonic attains the
lower branch by concentrating in a tube of width \(\nu^{-1/2}\)
along a great circle.
The exponents
\[
 \frac{n-1}{2}-\frac np
 \quad\text{and}\quad
 \frac{n-1}{2}\left(\frac12-\frac1p\right)
\]
agree at \(p=p_c=2(n+1)/(n-1)\), where both equal \(1/p_c\).
A pointwise gain interpolated with the universal bound at \(p_c\)
gives a saving that vanishes as \(p\) decreases to \(p_c\). We obtain a
gain at the meeting point by using arithmetic information on both
kinds of concentration.

\subsection{The critical estimate}\label{sec1.1}

Let \(M=\Gamma\backslash\mathbb H^n\) be a fixed compact congruence
arithmetic manifold of sectional curvature \(-1\). We normalize the eigenfunction and define its frequency by
\[
 -\Delta\phi=\lambda\phi,\qquad \|\phi\|_{L^2(M)}=1,\qquad
 \nu=\sqrt{\lambda},\qquad \lambda=\mu^2+(n-1)^2/4,\quad \mu\ge1 .
\]
Set \(N=n+1\), \(m=n-1\), \(Q=p_c=2N/m\) and \(h=\nu^{-1}\).
We use the standard spherical Hecke action at the unramified places,
outside a fixed finite set, as specified in Sections~\ref{sec4}
and~\ref{sec10}.

\begin{theorem}\label{thm:main}
Let \(n\ge4\) and let \(\phi\) be a joint eigenfunction of the
Laplacian and the unramified spherical Hecke algebras on \(M\).
For every arithmetic type, including orthogonal involutions and,
when \(n=7\), triality in type \(D_4\), one has
\begin{equation}\label{eq1}
 \|\phi\|_{L^Q(M)}\ll_M \nu^{1/Q-\delta_n}.
\end{equation}
With \(d=N^2\) for \(n\ne7\), \(d=784\) for \(n=7\),
\(k=3d+10\) and \(C=10^6N^{30}\), one may take
\begin{equation}\label{eq2}
 \delta_n=\frac{1}{512000\,N^4\,256^k\,C^{(2k+1)(k+2)}}>0 .
\end{equation}
\end{theorem}

The exponent depends only on \(n\). The implied constant and the
frequency threshold may depend on the field, the arithmetic
realization, the level and the exceptional set. We can replace
\(\nu\) by \(\mu\) in \eqref{eq1}. Throughout the proof we take
\(\nu\) sufficiently large, since the remaining spectral subspace is
finite dimensional. Neither a bound towards Ramanujan nor a
quasi-split hypothesis enters the proof.

In fact, at the good completely split primes it suffices to be an
eigenfunction of the two-step operator \(T_v^2\) of
Section~\ref{sec2} on the simply connected group, with a choice of
split model as in Section~\ref{sec9} in the trialitarian case. These
conditions may be imposed on the pullback to a fixed congruence
cover. The usual unramified eigenconditions on the orthogonal group
imply them. Section~\ref{sec10.1} specifies the precise geometric
action for which the proof also works on an arithmetic cover.
Commensurability alone does not give the spherical product laws.
The analogous questions for arbitrary correspondences on
noncongruence covers and for unrestricted eigenfunctions on general
nonarithmetic hyperbolic manifolds remain open.

For reference, the auxiliary parameters in the proof are
\[
 \begin{gathered}
 J(A)=A^k,\quad s_*=C^{-2},\quad
 \tau=\frac1{16J(C)},\quad A_*=\frac{C^4}{\tau^2},\quad
 b=\frac{s_*}{32J(A_*)},\\
 r=\frac Q2,\qquad \ell=r-\frac1{n(n-1)},\qquad
 t=\frac b{100N^3},\qquad \delta_n=\frac{t\tau}{10N}.
 \end{gathered}
\]
Substitution gives \eqref{eq2}. We prove the pointwise bound
\(\|\phi\|_\infty\ll_M\nu^{m/2-b}\) separately. Interpolating gives the following savings below and above \(Q\), respectively,
\[
 \delta_n\frac{1/2-1/p}{1/2-1/Q}\quad(2<p<Q),
 \qquad
 \frac Qp\delta_n+\left(1-\frac Qp\right)b\quad(Q<p\le\infty).
\]

\subsection{Relation to earlier estimates}\label{sec1.2}

\paragraph{Spectral windows and arithmetic hypotheses.}
For negatively curved compact manifolds Huang and Sogge
\cite[Theorem~1.1]{HS} obtain the factor \((\log\nu)^{-1/2}\) at
\(Q\) for windows of width \((\log\nu)^{-1}\). In particular their
bound applies to individual eigenfunctions. For regular spectral
parameters on compact locally symmetric quotients, Harris, Hou and
Huang \cite[Theorems~1.1 and~1.2]{HHH} remove a logarithmic loss
in the critical joint spectral estimate for invariant differential
operators. In rank one the resulting power is \(\nu^{1/Q}\).
Our unit window estimate in Section~\ref{sec11} restricts the
range of the projector by fixing finite-place Hecke eigenvalues.

Marshall's sup-norm estimates \cite[Theorems~1.1 and~1.3]{Mar}
require quasi-splitness at the relevant real place. For \(n\ge4\),
\(\mathrm{SO}_0(n,1)\) has real rank one, whereas a quasi-split
orthogonal form in \(N\) variables has Witt index at least
\(\lfloor(N-1)/2\rfloor\ge2\). Marshall's three-dimensional
corollary \cite[Corollary~1.5]{Mar} assumes an index-two subfield of
the invariant trace field. A different concentration problem in
real dimension four arises in the work of De Faveri and Shem-Tov
\cite[Theorem~1]{DFST}, who prove mass equidistribution for Pitale
lifts on a noncompact arithmetic quotient.

\paragraph{Tube bounds and the two endpoints.}
In dimension three, Hou \cite[Theorem~1.2 and Corollary~1.3]{Hou}
obtains a tube norm saving of \(1/20\) up to \(\varepsilon\)
and an \(L^p\) saving of \((4/p-1)/20\) for \(10/3<p<4\) in his
arithmetic setting. The exponent of Gao, Wu and Xi
\cite[Corollary~1.1]{GWX} is \(11/20-6/(5p)+\varepsilon\) for
\(22/7\le p<4\). Both limiting powers at \(4\), before the
\(\varepsilon\) loss, are \(1/4\).
In Liu and Xi \cite[Theorem~1.1]{LX} the power of the
Kakeya--Nikodym norm is \(2(n+1)/(p(n-1))-1\), which vanishes at
\(Q\). The endpoint in Qian \cite[Theorem~1.1]{Qian} is
\(2(n+2)/n<Q\). We use the bilinear oscillatory integral estimate
of Blair and Sogge \cite[Theorem~3.3]{BS} at a product exponent
strictly between \((n+2)/n\) and \(Q/2\). This leaves room to insert
a separate pointwise saving before taking the square root.

\paragraph{Quaternion quotients.}
Hou and Huang \cite[Theorem~1.1]{HH} prove the critical \(L^6\)
exponent \(5/36+\varepsilon\) for Hecke--Maass forms on the compact
arithmetic surfaces they consider. In our earlier work~\cite[Theorem~D]{PW} we obtained
critical \(L^6\) and \(L^4\) savings on principal congruence
quaternion quotients in dimensions two and three, even for unit
windows with specified Hecke eigenvalue patterns. We adapt the
angular decomposition and the quaternion return counts of that
paper. Section~\ref{sec8} treats \(n=3\) using only unramified
norm-one operators, with no numerical improvement over Theorem~D.
Theorem~\ref{thm:main} gives the saving \eqref{eq2} for every
\(n\ge4\) and every arithmetic type, independently of the field
degree. The proof uses no estimates from unpublished work.

\subsection{How the two concentration estimates interact}\label{sec1.3}

For the orthogonal models, mark a lattice by a tuple of self-adjoint
endomorphisms. A neighbour usually raises the least exponent clearing
their denominators by two. The difficulty comes from the neighbours
that preserve the height. For example, at a nonisotropic residue
vector the isotropic directions in its orthogonal complement number
\(q^{m-1}+O_n(q^{m-2})\). Even after normalization by \(q^{-m/2}\)
this leaves order \(q^{(n-3)/2}\). Section~\ref{sec2} keeps the signs
of the two orders of taking a forward and a horizontal step.
Their difference is a centred incidence matrix, and its norm gives
the mass inequality \eqref{eq9}.

Sections~\ref{sec3} and~\ref{sec4} turn this inequality into an
estimate on the quotient. Small rational linear relations among
the entries of a point or geodesic projector determine a rational
subspace. Its basis provides the mark. A new denominator at one
prime distinguishes the resulting labels from those at every
other prime. In dimension seven triality may prevent the vector
endomorphism algebra from descending. Section~\ref{sec9} then marks
an orbit of a connected stabilizer and proves the corresponding
inequality by restricting even Hecke kernels to that orbit.

The overlap of tubes with separated axes lies in a small ball. The universal
ball bound therefore suffices for the tube saving in Section~\ref{sec5}.
Conversely, a short geodesic meeting two separated balls must stay
near their joining line. The tube saving thus bounds the sum of
the masses of many balls in Section~\ref{sec6}. In
Section~\ref{sec7} we use the tube saving for nearly parallel
products and the resulting pointwise saving for transverse products.

\section{A local estimate for the square of the Hecke operator}\label{sec2}

We first consider a central simple \(F\)-algebra of degree \(N\) with
orthogonal involution. It splits at the distinguished real place with
Lorentz signature, and the group is compact at the other real places of
the totally real field \(F\). The action on self-adjoint elements is
defined over \(F\) even when the vector representation is not. At a
good split finite place this gives an ordinary orthogonal lattice problem.
Our aim is to control the mass at height zero by the mass at a bounded
number of positive heights. We keep the full square of the neighbour
operator since a single step can change the vertex type.

Fix such a place with odd residue cardinality \(q\) and uniformizer \(\pi\). Write
\(\mathcal O\) for the valuation ring and \(\mathbb F_q\) for its residue field. Let
\(\mathcal L\) be the graph of self-dual lattices of a fixed split orthogonal space of
dimension \(N\) over the local field, with the symmetric pairing denoted by parentheses.
Join two lattices if their intersection has index \(q\) in each. Put
\[
 Tf(y)=q^{-m/2}\sum_{x\sim y}f(x).
\]
The operator \(T^2\), including its full diagonal multiplicity, belongs to the spherical
algebra of the spin group. Indeed the elementary translation of a neighbour has
cocharacter \(e_1\) in orthogonal coordinates. Every endpoint after two steps has even
coordinate sum, hence cocharacter in the coroot lattice of \(B\) or \(D\). More explicitly
the unnormalized square has coefficients \(\#\{x\sim y\},1,q+1\) on the origin, \(2e_1\),
and \(e_1+e_2\), respectively, with the lattice interpretation below.

The split hyperspecial group acts transitively on each Cartan shell. Passing from the
orthogonal compact group to the image of the simply connected compact group preserves the
orbits because the diagonal unit torus in the stabilizer of the diagonal lattice accounts
for all unit spinor norms (a hyperbolic pair scaled by \(u,u^{-1}\) has spinor norm
\(u\)). This also follows from the Cartan decomposition for the simply connected
group~\cite{Sat,T}. Central signs act trivially. Thus the normalization in the displayed
sum is literal. For a four-dimensional vector space one takes both signs of the last
Cartan coordinate where appropriate.

\paragraph{A short amplifier.} We record an amplifier with zero identity coefficient for
Section~\ref{sec11}. Write \(D_q\) for the degree, \(c=D_q/q^m\), and \(d_4\) for the
identity coefficient of \(T^4\). With \(B_q=(D_q^2-D_q-D_q q^m)/(q+1)\), the two-step
formula gives
\[
 d_4=c^2+q^{-2m}\left(D_q q^m+(q+1)^2 B_q\right)\ge c^2+1 .
\]
Here \(1\le c\le2\) for large \(q\), by the Witt chart or the split degree formula
\(D_q=(q^{N-1}-1)/(q-1)+1_{2\mid N}q^{N/2-1}\), obtained by counting zeroes with a fixed
first hyperbolic coordinate and recursing on the orthogonal complement. On a
\(T^2\)-eigenvalue \(x\), either \(|x-c|\ge1/6\) or \(|x^2-d_4|\ge 1-(2c+1/6)/6>1/6\). At
each chosen prime use the corresponding \(T^2-cI\) or \(T^4-d_4I\), times the sign of its
eigenvalue. Thus for a set \(\mathcal P_L\) of the chosen places of norms in \([L,2L]\),
put
\[
 \mathcal T_L=\sum_{v\in\mathcal P_L}
    \operatorname{sgn}(x_v^{j_v}-d_{2j_v,v})
                     \big(T_v^{2j_v}-d_{2j_v,v}I\big),\qquad
 j_v=\begin{cases}1& |x_v-c_v|\ge1/6,\\2&\text{otherwise},\end{cases}
\]
where \(x_v\) is the eigenvalue of \(T_v^2\) and \(d_{2,v}=c_v\). Its eigenvalue is at
least \(\#\mathcal P_L/6\), with bounded coefficients on normalized short paths. The
endpoints \(L\) of the prime intervals are fixed powers of \(\nu\) given in
Sections~\ref{sec4}--\ref{sec6}.

We use the full equation for \(T^2\) in the proof below, to preserve a cancellation that
would be lost by estimating this amplifier term by term.

All graph computations also hold on the marked quotient specified in Section~\ref{sec4}.
Sums count incidences with multiplicity. The argument uses only sums over bounded paths,
reversal of paths, and partitions of the stars of vertices.

\subsection{Neighbours and heights}\label{sec2.1}

At a lattice \(y\), neighbours are parametrized by isotropic lines \(\alpha\subset y/\pi
y\). Choose a primitive isotropic lift \(a\) (lift by successive correction against a dual
vector). The neighbour is
\begin{equation}\label{eq3}
 y_\alpha=\{v\in y:(v,a)\in\pi\mathcal O\}+\mathcal O\pi^{-1}a .
\end{equation}
The congruence of the norm modulo \(\pi^2\) gives independence of the lift, and the
reverse construction uses the image of \(\pi y\) in \(y_\alpha/\pi y_\alpha\). To see
exhaustiveness, the intersection with \(y\) is the preimage of the perpendicular to the
line \(\pi y_\alpha\bmod\pi y\), by self-duality. In a Witt basis \(a,U,a^*\) the changes
are the factors \(\pi^{-1},1,\pi\).

Mark a vertex by a fixed tuple of self-adjoint endomorphisms \(A_i\) of the ambient space,
of bounded tuple length. In this section \(k\) denotes a height, independently of the
exponent in \eqref{eq2}. The height of the marked lattice is the least integer \(k\ge0\)
such that every \(\pi^k A_i\) preserves its lattice. We suppose at least one of the
reductions is nonscalar at every height-zero vertex under consideration. This will follow
from an invariant trace calculation. At positive height some leading reduction is nonzero
by minimality, and the leading endomorphisms have nilpotent reduction if the
characteristic coefficients of the original endomorphisms are integral, as they are
throughout the application.

Heights change by at most two. A step from height \(k\) to \(k+2\) is called a forward
step. It is characterized by
\begin{equation}\label{eq4}
 (a,\pi^k A_i a)\not\equiv0\bmod\pi
                         \quad\text{for some }i.
\end{equation}
Indeed integrality of an endomorphism is integrality of its bilinear form on the lattice.
Only the entry on \(\pi^{-1}a\) twice can raise the height by two. The number of forward
steps is \(q^m+O_N(q^{m-1})\), uniformly in the tuple. The quadric has
\(q^m+O_N(q^{m-1})\) lines by using an affine Witt chart \((1,u,-(u,u)/2)\), with the
complement of size \(O_N(q^{m-1})\). A nonscalar self-adjoint map gives a nonzero
polynomial of degree at most four on this chart, since a quadratic form vanishing
identically on the chart is a multiple of the defining form by division or irreducibility.
The elementary polynomial zero bound now applies.

\emph{At most two neighbours have strictly smaller height.} At positive height choose one
nonzero reduced quadratic form \((v,\pi^k A_i v)\). Any downward line \(\alpha\) forces
this form to vanish on the hyperplane \(\alpha^\perp\), since the neighbour contains its
preimage. Its linear equation must be a factor, giving at most two choices. When the
height drops by two, the form is a multiple of the square of that equation, by writing it
in the basis of \eqref{eq3} in the reverse direction. In particular the parent of a
forward step is unique.

Let \(P_k\) denote restriction to height \(k\), \(D_k=P_kTP_k\) and \(U_k=P_{k+2}TP_k\).
With the natural counting or invariant \(L^2\) measure we have
\begin{equation}\label{eq5}
 \|P_j T P_k\|\le C_N\ (j\ne k),\qquad
 U_k^*U_k=I+O_N(q^{-1}),\qquad \|T\|\le C_N q^{m/2}.
\end{equation}
The first bound follows from Schur's test using the two downward edges and the full
degree. The second follows from the unique parent and \eqref{eq4}. We use no bound of
order one on \(D_k\).

\subsection{A centred incidence matrix}\label{sec2.2}

Let \(V\) be a nondegenerate space of dimension \(N\) over the residue field. Fix a
nonscalar self-adjoint \(B\). Rows are any isotropic lines \(\alpha\) with
\((\alpha,B\alpha)\ne0\), columns any isotropic eigenlines \(\beta\) of \(B\). Then
\begin{equation}\label{eq6}
 \left\|\big(q\,1_{\alpha\perp\beta}-1\big)_{\alpha,\beta}\right\|_{2\to2}
                    \ll_N q^{(m+1)/2}.
\end{equation}
Split columns according to their eigenspaces \(E\), of dimension \(a\) and codimension
\(c\ge1\). Every row is outside \(E\). If its restriction as a covector to \(E\) is
nonzero, each projective value occurs \(O(q^{c-1})\) times. In fact normalize the
covector, and impose the isotropic equation on an affine translate of \(E^\perp\). To
check that the polynomial is nonzero, suppose first that \(E^\perp\) is totally isotropic.
Then the linear term is nonzero since the row lies outside \(E\). Otherwise its quadratic
part is nonzero.

For all projective covectors and all projective columns in \(E\) the matrix with these
same entries has norm at most \(q^{a/2}\). Its column Gram matrix is \(q^a I-(q-1)\mathbf
1\mathbf 1^t\), by counting all covectors including zero and then deleting zero and
dividing by \(q-1\). This proves \eqref{eq6} for the nonzero restrictions.

Zero restrictions require \(E^\perp\) not totally isotropic, and number \(O(q^{c-2})\)
(none for \(c=1\)). There are at most \(O(q^{a-1})\) columns. The Frobenius bound for
these rows suffices. This proof also handles degenerate eigenspaces.

\subsection{Cancellation between two successive heights}\label{sec2.3}

The horizontal operators \(D_k\) may be large. The following commutator measures the error
in interchanging a horizontal and a forward step.
\begin{equation}\label{eq7}
 \|D_{k+2} U_k-U_k D_k\|\ll_N1.
\end{equation}
Suppress the normalization \(q^{-m}\) temporarily. From \(y\) of height \(k\) take a
forward step along \(\alpha\) to \(x\), and then a step to \(z\) of height \(k+2\). At
\(x\) the line for \(z\) must be different from and perpendicular to the reverse line. A
nonperpendicular step increases height to \(k+4\), since the leading form at \(x\) is a
nonzero square on the reverse covector.

Recall the elementary description of such perpendicular paths. In the basis
\(x=(\pi^{-1}a,U,\pi a^*)\) the second line is represented by \(b+c\pi a^*\), with \(b\) a
primitive isotropic vector of \(U\). In the original lattice \(y\) this produces a
two-dimensional totally isotropic plane \(P=\langle\bar a,\bar b\rangle\), with
\begin{equation}\label{eq8}
 z\cap y=\{v\in y:\bar v\in P^\perp\},\qquad
     z=(z\cap y)+\mathcal O(\pi^{-1}a-cb^*)+
                         \mathcal O(\pi^{-1}b+ca^*).
\end{equation}
Here \(c\) is the residue coordinate of the second line. Lifts of \(c\) are immaterial and
\(b^*\) is a Witt dual. Formula \eqref{eq3} gives \eqref{eq8} by substitution. Conversely,
for a fixed plane, the lifts in \eqref{eq8} are parametrized by an alternating
\(2\times2\) matrix over the residue field, since the added dual coordinates must have
zero symmetric part.

Each line of \(P\) gives exactly one intermediate neighbour by using it as the first basis
vector in \eqref{eq8}. These are all common neighbours since the quotient of length two
must be spanned by the two successive added directions. More explicitly, any common
neighbour contains \(y\cap z\) by the two indices and has its added direction in \(\pi
z\bmod\pi y\).

For a nonperpendicular second line the relative elementary divisors are instead a single
pair \(\pi^{\pm2}\), and the intermediate is determined uniquely by its first line \(\pi^2
z\bmod\pi y\). Its other divisors are units by the index bound and self-duality. There are
exactly \(q^m\) nonperpendicular second choices in the affine Witt chart at the
intermediate lattice. The only remaining possibility is reversal. This proves the square
formula of Section~\ref{sec2}.

At \(z\), the images of the leading matrices \(\pi^{k+2} A_i\bmod\pi\) span a nonzero
subspace \(R\) of the reverse plane \(P'=\pi y\bmod\pi z\). Indeed in \eqref{eq8} their
forms are supported on the two added coordinates, with blocks the restrictions of
\((v,\pi^k A_i v)\bmod\pi\) to \(P\). We distinguish two cases.

\begin{itemize}
\item If \(\dim R=2\), the plane \(P'\) is determined. There is at most one possible
lattice \(y\) of height at most \(k\) across that plane. To verify this, use the basis of
one such \(y\) so that \(z\) has generators \(\pi^{-1}a,\pi^{-1}b\), the unchanged
complement and \(\pi a^*,\pi b^*\), absorbing the skew correction in the Witt basis.
Another \(y'\) over the same reverse plane keeps \(a,b\) and adds to \(a^*,b^*\) a skew
combination of \(\pi^{-1}a,\pi^{-1}b\) modulo the common intersection. Pairing these two
generators against \(a,b\) with \(\pi^k A_i\) forces the reduced restriction block times
the skew difference to vanish. Some block is nonzero and every nonzero two-dimensional
skew difference is invertible.
\item If \(\dim R=1\), the neighbour \(u=z_R\) is determined and is intermediate for every
possible \(y\). If its height exceeds \(k\), there are at most two possible \(y\)'s by the
downward bound. Its height cannot be below \(k\) as it is adjacent to \(z\).
\end{itemize}

These cases with at most two inputs per output give a bounded normalized operator. The
number of plane endpoints per input is \(O(q^{2m-2})\). To count them, observe that there
are \(O(q^m)\) first steps, \(O(q^{m-1})\) perpendicular choices at the intermediate, and
\(q+1\) paths for each plane endpoint. The perpendicular bound follows by counting on the
tangent hyperplane modulo its radical. Each entry counts at most \(q+1\) paths. Schur's
test gives \(O(q^{-m}q\,q^{m-1})=O(1)\).

It remains that \(u\) has height \(k\), so \(z\) is a forward child of \(u\). In the star
at \(u\) let \(\alpha\) point to \(z\) and \(\beta\) to \(y\) of the same height as \(u\).
If these are perpendicular, \eqref{eq8} gives precisely \(q\) forward-first paths from
\(y\) to \(z\). On the plane at \(y\) the common radical of the leading blocks is the line
giving \(u\). It lies in the radical because its neighbour preserves integrality of every
\(\pi^k A_i\), which implies that it is an eigenline modulo \(\pi\). Some restriction is
nonzero because the height at \(z\) is \(k+2\). Thus all the other \(q\) lines satisfy
\eqref{eq4}. If the directions are not perpendicular the only path goes via \(u\) and does
not start forward.

The path through \(u\) contributes once to \(U_kD_k\) in either case.
Thus on this star the entry of the commutator, with the normalization restored, is
\[
 q^{-m}\big(q\,1_{\alpha\perp\beta}-1\big)
  =q^{-m}
   \begin{cases}
      q-1,&\alpha\perp\beta,\\
      -1,&\alpha\not\perp\beta.
    \end{cases}
\]
This is the cancellation needed to apply \eqref{eq6}. Split the forward rows by a
witnessing \(i\) in \eqref{eq4}. Every horizontal column is an eigenline for that same
leading matrix by \eqref{eq3}. The rows in distinct stars have disjoint outputs by
uniqueness of the parent. Summing the squared column norms over the stars uses each input
at most \(O_N(q^{m-1})\) times, by \eqref{eq4}. Hence the squared norm is
\(O_N(q^{-2m}q^{m+1}q^{m-1})=O_N(1)\), proving \eqref{eq7}. The argument for a
perpendicular pair at \(u\) uses the same formula \eqref{eq8} with \(u\) as intermediate,
so it includes every subtraction term.

\subsection{Escape for an eigenfunction of the square}\label{sec2.4}

\begin{proposition}[Escape from height zero]\label{prop:escape}
Let \(K=40N\). Suppose \(T^2f=a^2f\) with \(a\ge0\), and let \(f_j=P_jf\).
For all sufficiently large \(q\),
\begin{equation}\label{eq9}
 \|f_0\|^2\ll_N q^{1/2}\sum_{j=1}^{K}\|f_j\|^2 .
\end{equation}
\end{proposition}
We require square integrability only through height \(K\). All equations hold on both
vertex types together, extending by zero from either if needed. The eigenvalue is
nonnegative since the unmarked square is the composition of an incidence operator with its
adjoint.

\begin{proof}Suppose that \eqref{eq9} fails along \(q\to\infty\). Normalize \(\|f_0\|=1\)
and assume \(\|f_j\|=o(q^{-1/4})\) for \(1\le j\le K\). Write \(g=Tf,\ Tg=a^2
f,\ G_j=\|g_j\|,\ F_j=\|f_j\|\). The off-height parts of \(T\) are bounded by \eqref{eq5}.
Write \(T_{ji}=P_jTP_i\) and \(g_j=P_jg\). By self-adjointness of \(D_j\),
\[
 G_j^2-a^2F_j^2
 =\operatorname{Re}\sum_{1\le |i-j|\le2}
 \big(\langle T_{ji} f_i,g_j\rangle-\langle f_j,T_{ji}g_i\rangle\big).
\]
It follows that
\begin{equation}\label{eq10}
 G_j^2\le a^2 F_j^2+
 C_N\!\!\sum_{1\le|i-j|\le2}\!(G_j F_i+F_j G_i).
\end{equation}
Only nonnegative indices occur in the sums. We first show that \(G_j\ll1+a\) for \(0\le
j\le 10\). Put \(H_j=G_j/(1+a)\). With \(M_u=\max_{j\le K-2-2u} H_j\),
\[
 H_j\ll 1+q^{-1/8} M_u^{1/2}\quad (1\le j\le K-4-2u),\qquad
 H_0\ll1+\max(H_1,H_2)^{1/2}.
\]
Consequently \(M_{u+2}\ll 1+q^{-1/8}M_u^{1/2}\) (use \(\sqrt{x}\le1+x\)). Starting with
\(M_0\ll q^{m/2}\), each iteration replaces an exponent \(e\) by \(\max(0,e/2-1/8)\).
After \(2N\) iterations it is zero and \(K-2-8N\ge10\). Then \eqref{eq10} gives
\begin{equation}\label{eq11}
 G_j=o(1+a)\quad(3\le j\le 6).
\end{equation}

Set \(U=U_0\). All scalar products in the rest of the argument are real parts. For bounded
\(a\), \(D_0 f_0=g_0+o(1)\) is bounded. Thus \(D_2 U f_0=O(1)\) by \eqref{eq7}. Pair
\(g_2\) with \(U f_0\) to get
\[
 (g_2,U f_0)=\|U f_0\|^2+o(1)=1+o(1).
\]
Pairing instead with \(g_2\) gives \(G_2^2=(g_2,U f_0)+o(1)\), since \(D_2 g_2=a^2
f_2-\sum_{i\ne2}P_2 T g_i=O(1)\). Hence \(g_2=U f_0+o(1)\) in norm. At height 4 pair
\(Tg=a^2 f\) with \(U_2 U f_0\). The \(g_2\) contribution tends to 1 by \eqref{eq5}, the
other off-height terms tend to zero by \eqref{eq11}, and the diagonal term tends to zero
since \eqref{eq7} twice gives \(D_4 U_2 U f_0=O(1)\). This is a contradiction.

It remains to consider a subsequence on which \(a\to\infty\). The identity preceding
\eqref{eq10} gives \(G_0^2=a^2+O(a)\). Also \(G_1+G_2=o(a)\) by \eqref{eq10}, and
\(D_0 g_0=a^2 f_0+o(a),\ D_0 f_0=g_0+o(1)\).
As above,
\[
 (g_2,U f_0)=(f_2,U g_0)+1+o(1).
\]
Testing the equation for \(Tg\) at height 2 against \(U g_0\) gives, by \eqref{eq5},
\eqref{eq7} and \eqref{eq11},
\begin{equation}\label{eq12}
 a^2(f_2,U g_0)=\|U g_0\|^2+a^2(g_2,U f_0)+o(a^2).
\end{equation}
Indeed the commutator costs \(O(G_2G_0)=o(a^2)\). Subtracting gives \(0=2+o(1)\) after
division by \(a^2\). This proves \eqref{eq9}.\end{proof}

\section{Rational approximation and separation of labels}\label{sec3}

The real projectors of points and geodesics need not be rational. We approximate each by
one real linear combination of rational endomorphisms. We will need the \emph{same}
coefficients to separate all the transported tuples, with an exponent independent of the
field degree.

Let \(V\) be the \(F\)-space of self-adjoint endomorphisms for the involution, with the
conjugation action. Write \(D=\dim V\le d\), fix coordinates over \(F\) and a lattice at
each finite place given by these coordinates outside a fixed set. At good split places use
the self-adjoint integral matrices.

At the distinguished real place, a point or an unoriented line in hyperbolic space is
represented by the orthogonal projector \(P\) onto its timelike line or its Lorentz
two-plane. We use a bounded set of such projectors in a fixed compact chart. None is
scalar. The norms at a point \(z\in\mathbb H^n\) are transported from a
maximal-compact-invariant Euclidean norm at the origin and are denoted by \(|\cdot|_z\).
At the remaining real places use invariant norms. On compact sets of \(z\) these are
uniformly equivalent to fixed coordinate norms.

Take \(L\) large and fix \(A\ge C\). The following construction yields a scale \(H\) with
\begin{equation}\label{eq13}
 \begin{gathered}
 H=L^{A^i},\qquad E_i=A^{3d+4-i},\qquad 0\le i\le D,\\
 S=L^{-2E_{i+1}},\quad \rho=L^{-E_i/2},\quad D'=10^5N^{12}.
 \end{gathered}
\end{equation}
It gives a bounded-length tuple \(\mathbf v=(v_j)\) of elements of \(V(F)\) and real
scalars \(c_j\) at the distinguished place with
\begin{equation}\label{eq14}
 \left|P-\sum_j c_j v_j\right|\ll \rho^{3/2}.
\end{equation}
For fixed data at the exceptional places, labels are tuples \(w=(w_i)\) satisfying the
following three conditions.

\begin{enumerate}
\item They have the same invariant traces \(\tr(w_i)\), \(\tr(w_i w_j)\) as \(\mathbf v\)
(reduced trace in the algebra), and each entry has the same reduced characteristic
polynomial as its counterpart in \(\mathbf v\). At the other real places their invariant
norms are bounded by the corresponding norms of \(\mathbf v\) plus 1.
\item At finite places they obey the lattice denominator bounds of \(\mathbf v\), allowing
up to \(K\) additional powers at \emph{one} chosen split degree-one prime over a rational
prime in \([L,2L]\) where \(\mathbf v\) is integral. This includes the original bounds
with no extra prime. At fixed bad places use any fixed compact-open-invariant lattice and
the corresponding bounds.
\item On a fixed compact chart at the distinguished place require \(|w_i|\le
C_M(1+|v_i|)\) in coordinate norms, with any fixed enlarged constant.
\end{enumerate}

Then there are at most \(O_M(H^{D'})\) such labels and the combinations \(X(w)=\sum c_i
w_i\) for distinct labels have distance at least \(S\) there. For a pointwise assertion in
a chart we can enlarge it by a fixed amount throughout. There are \(\gg_M L/\log L\)
usable primes, common to the tuple, at which every height-zero tuple satisfying the trace
conditions has a nonscalar reduction.

\paragraph{Heights.} For a list of field elements let \(B\) be the norm of their common
denominator ideal times the product over real embeddings of the maximum of 1 and their
absolute values there. For an extension field we use the same definition over all
embeddings into \(\mathbb C\), counting conjugate embeddings separately. The height of a
product is at most the product of the heights. For concatenation and addition the same
bound holds up to a constant depending on the fixed data and the number of terms. In
particular any nonzero entry has distinguished absolute value \(\ge1/B\). A determinant of
order \(j\) in a matrix of joint height \(B\) has height \(O_F(B^j)\), and the same bound
holds jointly for all its minors of order at most \(j\).

\paragraph{Stabilization of the relations.} For \(0\le i\le D+1\), take the span over
\(F\) of the rows \(a\in F^D\) with
\[
               B(a)\le L^{A^i},\qquad |aP|\le L^{-E_i}.
\]
These spans are increasing, so two consecutive ones agree. Let \(i\) be the smaller of the
two indices and choose independent generating rows at this scale. Their joint height is at
most \(H^D\), and solving with a nonzero maximal minor gives a basis \(v_j\) of the common
kernel in free-coordinate form of joint height \(O_F(H^{2D^2})\). Indeed the minors have a
common denominator bound and the reciprocal of the pivot determinant has the same height
as the determinant. Give this basis coefficients \(c_j=P_{b_j}\) at the free coordinates
\(b_j\). Cramer's rule bounds the error by \(O_M(H^{3D^2}L^{-E_i})\), proving \eqref{eq14}
and in particular excluding an empty basis.

\paragraph{Packing and separation.} Every permitted tuple has joint height at most
\(H^{10d^2+3K}\) for large \(L\), by the archimedean bounds and the additional denominator
cost \((2L)^K\). Fixed changes of coordinates and finitely many fixed lattice changes only
affect constants. Distinct tuples differ in a coordinate by at least \(H^{-2(10d^2+3K)}\)
at the distinguished place. Ordinary real packing in at most \(d^2\) coordinates gives the
asserted cardinality since \(3(10d^2+3K)d^2<D'\).

If \(w\ne w'\), choose a coordinate where the list of differences is nonzero. Put that
list on the free coordinates of a row and zero on all other coordinates. This row has
height at most \(H^{3(10d^2+3K)}\le H^A\) and does not annihilate the common kernel. Its
value on \(P\) therefore has modulus \(>L^{-E_{i+1}}\). This proves the stronger
separation needed for \eqref{eq13}. The packing dimension is at most \(d^2\),
independently of \([F:\mathbb Q]\).

\paragraph{Choice of primes.} Take rational primes in \([L,2L]\) splitting completely in a
fixed normal extension over which all the data split, choosing one place over each, by the
fixed-field Chebotarev theorem~\cite{LO}. The tuple is integral away from primes dividing
its denominator. Some
\[
     \tr(v_j v_k)-N^{-1}\tr(v_j)\tr(v_k)
\]
is nonzero, since the analogous quadratic expression on \(P\) is \(a-a^2/N>0\) for rank
\(a=1,2\), and \eqref{eq14} holds. Delete primes of the denominator and primes at which
this nonzero entry is not a unit. Their number in this interval is \(O_M(1+\log H/\log
L)\), by the height bounds. The trace conditions now give the required nonscalar
reduction.

\section{Applying the local inequality on the quotient}\label{sec4}

To sum the local inequalities over primes, we unfold all of them onto a single fundamental
domain. Work with the simply connected group \(G\), acting on \(V\) through the adjoint
group, a fixed compact open \(K_f=\prod_u K_u\subset G(\mathbb A_f)\) hyperspecial away
from finitely many places, and \(\Gamma\) the image of \(G(F)\cap K_f\) at the
distinguished place. Passing to a fixed smaller neat level or lifting from a finite
extension with the stated Hecke compatibility costs a fixed factor. Here \(\mathbb A_f\)
denotes the finite adeles of \(F\). Strong approximation off the archimedean
places~\cite{PR} identifies the quotient with
\[
 G(F)\backslash(\mathbb H^n\times G(\mathbb A_f)/K_f).
\]
The compact real factors have been divided out. The image at the noncompact real factor
acts by the usual orientation-preserving isometries. For just one selected prime \(v\) we
may equivalently take
\begin{equation}\label{eq15}
 \Gamma^{(v)}\backslash (\mathbb H^n\times\mathcal L_{\mathrm{even}}),
 \qquad \Gamma^{(v)}=\{g\in G(F):g_u\in K_u\ \text{at finite }u\ne v\},
\end{equation}
with the action at \(v\) on lattices, and with the even orbit of a base lattice. Indeed
the rational group with the given outside conditions is dense at \(v\) by strong
approximation. The Cartan decomposition and unit-spinor-norm observation of
Section~\ref{sec2} identify this orbit with the even vertices. There is also one odd orbit
since the translations of odd coordinate sum form the other coset modulo the coroot
lattice and the compact torus corrects spinor norms.

In \eqref{eq15} fix the other finite coordinates at the base. At the even base vertex one
recovers the original quotient for every \(v\).

For the orthogonal group formulation the even double cosets restrict to the simply
connected ones because the right cosets have representatives in the image of Spin by the
same compact torus correction, and equivalence inside that image is exactly modulo the
image of its compact subgroup. This proves the compatibility on congruence components. A
central kernel acting trivially can throughout be divided out.

Write \(W_0\) for the common kernel in Section~\ref{sec3}. Mark \eqref{eq15} by all tuples
\(w\in V(F)^{\dim W_0}\) with the invariant conditions of Section~\ref{sec3} and the
finite conditions \emph{away} from \(v\). Transport tuples by the rational action. The
height at \(v\) is measured relative to the current lattice vertex. We will restrict
\((z,w)\) to invariant measurable sets, the same for all vertices, so the Hecke step at
fixed \(z,w\) does not differentiate or cut any test function.

For both types use the quotient of hyperbolic volume times counting measure on tuples and
vertices, with inverse stabilizer weights if necessary. To justify path reversal in the
integral, unfold on the quotient of the space of paths, using the index of its stabilizer
in the initial vertex stabilizer, then use its terminal vertex instead. Equivalently take
almost every \(z\), outside the countable union of fixed sets of nonidentity rational
isometries, and use the ordinary fundamental-domain partition on each discrete vertex and
label fibre. This proves the adjoint identities on the marked quotient. In particular the
estimate \eqref{eq6} applies separately on each star, and the argument for \eqref{eq7}
survives integration over the quotient.

Each bounded-height slab subject to the archimedean bounds below is of finite measure. For
the odd orbit this follows also by moving one step to the even orbit and increasing the
height bound by two.

Pull back the original eigenfunction to the even orbit independently of the labels, set it
equal to zero on odd vertices and restrict to the invariant domain. It satisfies the
hypothesis of \eqref{eq9} because \(T^2\) acts at fixed \(z,w\).

At the base vertex let \(\mathcal W_0\) denote the tuples with the original finite bounds
and let \(\mathcal W_v\) denote the tuples with an additional positive denominator
exponent at \(v\) at most \(K\), with the original bounds elsewhere. The sets \(\mathcal
W_v\) are pairwise disjoint, and each misses \(\mathcal W_0\). Write \(\Omega_w\) for the
section of the invariant domain over \(w\) and \(\mathcal F\) for a compact fundamental
domain up to null sets. For each prime, unfolding the norm at the base vertex gives the
same integral over \(\mathcal W_0\) on the left of \eqref{eq9}. Summing over the \(\gg_M
L/\log L\) primes and dividing by their number gives
\begin{equation}\label{eq16}
 \int_{\mathcal F}\sum_{w\in\mathcal W_0}1_{\Omega_w}|\phi|^2
 \ll_M L^{-1/2}\log L
 \int_{\mathcal F}\sum_v\sum_{w\in\mathcal W_v}1_{\Omega_w}|\phi|^2 .
\end{equation}
The term \(q^{1/2}\) in \eqref{eq9} is affordable because of disjointness over the primes.
The disjointness is used before summing the geometric multiplicities. An absolute sum of
amplified kernels need not enjoy this estimate. For the tube application the length is
\(L=\nu^{s/J(C)}\) and for the point application it is \(L=\nu^{s_*/J(A_*)}\).

\section{Mass in thin geodesic tubes}\label{sec5}

Write \(T_R(\gamma)\) for the \(R\)-neighbourhood of a segment \(\gamma\). For \(0<s\le
s_*\), put \(R=\nu^{-s}\) and choose
\[
               A=C,\qquad L=\nu^{s/J(C)} .
\]
Uniformly for geodesic segments \(\gamma\) of bounded length we claim
\begin{equation}\label{eq17}
 \|\phi\|_{L^2(T_R(\gamma))}\ll_{M,s}\nu^{-s\tau}.
\end{equation}
Bounded fixed multiples of \(R\) are allowed. All scales \(s\) in this proof can be fixed
before sending \(\nu\) to infinity. We use the classical local bound
\begin{equation}\label{eq18}
 \int_{B(x,u)}|\phi|^2\ll_M u,\qquad \nu^{-s_*}\le u\le1 .
\end{equation}
For a direct proof in the range used below, take a smooth symbol on a compact frequency
annulus, one near the unit cosphere, times a ball cutoff of width \(u\). Average along the
unit-speed flow for a short fixed time. The resulting symbol is \(O(u)\), with its
\(j\)-th derivatives \(O_j(u^{1-j})\) since the intersection time is \(O(u)\). Egorov and
the \(L^2\) symbol bound give \eqref{eq18} for \(u\ge\nu^{-s_*}\) by the quantitative
argument of Section~\ref{sec6}.

Apply \eqref{eq13}--\eqref{eq14} on the projector of a lifted full line, choosing a
compact region covering the segment. In \eqref{eq16} impose
\begin{equation}\label{eq19}
 |w_j|_z\le C_M(1+|v_j|),\qquad
 \inf_{\ell\ni z} |X(w)-P_\ell|_z\le C_M \rho
\end{equation}
where \(\ell\) ranges over full geodesics through \(z\). These are invariant conditions.
The original tuple covers the desired tube on the lift. To see this, move the original
line by a near-identity isometry sending a closest point to \(z\), and use \(R=o(\rho)\).
The integral on the left of \eqref{eq16} controls this lift up to a fixed factor, since
the compact region is covered by boundedly many translates of \(\mathcal F\). Moving a
translate back transports its tuple too.

In \(\mathcal F\) each nonempty section lies within \(O_M(\rho)\) of a fixed line meeting
a compact enlargement. Indeed choose one witnessing line and use equivalence of norms on
the compact region. The map from the space of unoriented lines to these projectors is a
smooth embedding. Its smooth local inverse takes the range of the projector in the
Grassmannian of nondegenerate planes. Distinct sections have lines separated by \(\gg S\).

In the Klein model, distance and Euclidean distance are comparable on a compact
enlargement and lines are straight. Two such tubes are either disjoint or intersect in a
ball of radius \(O_M(\rho/S)\). Indeed at a point of intersection the directions must
differ by \(\gg S\), modulo reversal, since nearby positions and directions determine
nearby lines. Project onto the normal complement of one direction to bound the length of
the overlap.

Writing \(k\) for the number of tubes through a point, the inequality
\(k\le1+\binom{k}{2}\) reduces the integral to the total mass and the sum over pairwise
intersections. Since \(E_{i+1}\ge A^i\) and \(A/2>2D'+2\), we have \(H^{2D'}\rho/S=o(1)\).
Thus \eqref{eq18} bounds the integral on the right of \eqref{eq16} by
\(1+O_M(H^{2D'}\rho/S)=O_M(1)\). All these radii exceed a constant times \(\nu^{-s_*}\) by
\eqref{eq13}. Taking square roots in \eqref{eq16} gives \(O_M(L^{-1/4}\sqrt{\log L})\),
which implies \eqref{eq17} since \(L^{-1/16}=\nu^{-s\tau}\).

\section{Mass in separated balls and the pointwise bound}\label{sec6}

Use \(A=A_*,\ L=\nu^{s_*/J(A_*)}\) in \eqref{eq13}. Take the projector of a point \(x\)
and impose the first condition of \eqref{eq19} and
\[
                       |X(w)-P_z|_z\le C_M\rho .
\]
The base section covers \(B(x,\rho)\). In a compact region, the sections are contained in
\(O_M(H^{D'})\) balls of radius \(C_M'\rho\) whose centres are separated by \(\gg_M S\),
by the same smooth inverse argument. We show that the \emph{sum} of their masses in the
chart is \(O_M(\rho)\).

Applying \eqref{eq18} to each ball separately would introduce a factor \(H^{D'}\).
Instead, after a short time average, we charge each double visit to a
tube. The tube bound \eqref{eq17} will absorb the number of pairs.

\paragraph{Short-time propagation.} On a fixed coordinate domain use Weyl quantization on
half-densities, transferred by a fixed finite partition. Symbols supported in a fixed
momentum ball with derivatives of order \(j\) bounded by \(C_j h^{-\alpha j}\),
\(\alpha<1/2\), have uniform operator norm. A product has principal product modulo
\(O_{2\to2}(h^{1-2\alpha})\). A symbol between 0 and a constant has quadratic form between
the same bounds up to \(O(h^{1-2\alpha})\). This follows also by positive Gaussian
quantization and smoothing at scale \(\sqrt h\).

Fixed-time propagation under \(-h^2\Delta/2\) transports the symbol by the Hamiltonian
\(|\xi|_g^2/2\) modulo \(O_{2\to2}(h^{1-4\alpha})\) for the small \(\alpha\) used here. By
composition through first order the commutator divided by \(ih\) has principal Poisson
bracket with this error. Integration of the Heisenberg equation gives the assertion. Fixed
frequency cutoffs can be inserted on the eigenfunction at cost \(O(h^\infty)\) by
ellipticity. These steps use the standard semiclassical calculus, symbol bound and Egorov
theorem~\cite{Z}. In particular all positivity comparisons are between quadratic forms
with the indicated remainder. We use \(\alpha=2s_*\), or \(2t\) below. Factors such as
\(\rho^{-1}\) external to a symbol estimate can be charged separately.

\paragraph{Double visits.} Majorize each ball by a smooth cutoff equal to 1 there and
supported on twice the radius. Multiply by a fixed frequency cutoff, 1 near the cosphere
and supported in \(1/2<|\xi|_g<2\). Propagate as above and average with a smooth
nonnegative unit-mass time weight supported on a sufficiently short interval about 0.
Divide each averaged symbol by \(\rho\). The resulting \(a_j\) are bounded, with
derivatives \(O_k(\rho^{-k})\) by the \(O(\rho)\) intersection time. This also proves
\eqref{eq18} in its stated range of use with a single ball.

Use small charts and a fixed finite subdivision, so the entire flow calculation for one
group of balls takes place on one lift. In particular a trajectory meeting two distinct
doubled balls stays within \(C_M \rho/S\) of the joining geodesic for this short time
interval, by the straight-line model. With \(b_{ij}\) a cutoff to that enlarged spatial
tube on the chart, valued in \([0,1]\) and one on the needed region, we therefore have
\[
                 \sum_j a_j \ \le\ C_M\left(1+\sum_{i<j} b_{ij}\right)
\]
on the relevant frequency annulus. The inequality follows by counting the supports, and
may be multiplied on the right by a fixed frequency cutoff equal to 1 there. The
comparison error in expectations is \(O_M(H^{2D'}\rho^{-1}h^{1-8s_*})=o(1)\), by dividing
the sum by the number of terms before applying the symbol bounds.

Each spatial cutoff costs \(O_M((\rho/S)^{2\tau})\) in expectation by \eqref{eq17}, since
\(\rho/S=\nu^{-s'}\) for a fixed \(0<s'\le s_*\) from a finite list. In fact
\(s'=s_*(E_i/2-2E_{i+1})/J(A)\). Since \(E_i\ge A^{i+1}\), \(A/2-2>A/4\), \(\tau A\ge
C^4>8D'\) and \(E_i\le J(A)/A^6\), we have
\[
    2D'A^i < 2\tau(E_i/2-2E_{i+1}),\qquad
    E_i/2+2D'A^i<J(A).
\]
Thus the sum of the normalized ball masses is bounded. If the fundamental domain straddles
several charts, subdivide it first, keeping the distinct centres on each lift. No
separation of unrelated projected copies is needed.

\paragraph{Recovering the point value.} Applying \eqref{eq16} gives
\begin{equation}\label{eq20}
 \rho^{-1}\int_{B(x,\rho)}|\phi|^2
                   \ll_M L^{-1/2}\log L.
\end{equation}
The scale is allowed to depend on \(x\). The spherical mean at distance \(u\) is
\(\phi(x)\Phi_\mu(u)\) by the radial ODE and its regular initial value. The normalized
spherical function is the average of
\((\cosh u-\omega_1\sinh u)^{-m/2-i\mu}\) over \(\mathbb S^{n-1}\) with probability
measure. One obtains this formula by averaging the upper-half-space eigenfunction of value
1 at the basepoint. For \(u\in[\rho/2,\rho]\), stationary phase with parameter \(\mu u\)
gives
\[
 \Phi_\mu(u)=(\mu u)^{-m/2}
       \left(c_+(u)e^{i\mu u}+c_-(u)e^{-i\mu u}
                         +O_M((\mu u)^{-1})\right).
\]
The phase divided by \(u\) extends smoothly to the linear height function, the two poles
are uniformly nondegenerate, and the two leading coefficients are smooth and bounded away
from zero. On integration of the square against \(\sinh^m u\,du\), the cross term is
\(O_M(\mu^{-m-1})\) by one integration by parts, so the integral is \(\gg \rho\mu^{-m}\).
Cauchy--Schwarz for the spherical mean and \eqref{eq20} prove
\begin{equation}\label{eq21}
 \|\phi\|_\infty\ll_M \nu^{m/2-b}.
\end{equation}

\section{The critical bilinear estimate}\label{sec7}

We now use only the tube estimate \eqref{eq17} at \(s=t\) and the pointwise estimate
\eqref{eq21}. The decomposition into two angular regimes follows the approach of
\cite[Sections~3 and~13]{PW}. We will use the estimate of Blair and
Sogge~\cite[Theorem~3.3]{BS} on two separated pieces. The parameters following \eqref{eq2}
suffice. We keep the powers of the angular scale visible so that Section~\ref{sec8} can
use different parameters.

\subsection{Local representation}\label{sec7.1}

Use a finite partition into small coordinate and frequency patches near the unit cosphere
bundle. Write \(x=(v,y)\) with \(y\in\mathbb R^m\). The simple root of the characteristic
equation is
\[
        \xi_v=q_0(v,y,\xi'),\qquad (q_0)_{\xi'\xi'}\text{ definite}.
\]
Here \(q_0\) is a graph of an ellipsoid near a pole. Cut off on a slightly larger patch
throughout. If \(V=B\phi\) for a smooth fixed pseudodifferential localization, then \(\sum
V=\phi+O(h^\infty)\) and
\((hD_v-q_0(v,y,hD_y))V=O_{L^2}(h)\), where \(D_v=-i\partial_v\). To see this, divide the
symbol of the first-order expression times the cutoff by the defining quadratic polynomial
off its other root, and compose with the equation. We use fixed compact input buffers and
smooth cutoffs in all variables.

Solve \(\varphi_v=q_0(v,y,\varphi_y)\), \(\varphi(0,y,\eta)=y\cdot\eta\) on the enlarged
patch. The characteristic ODE for short fixed time gives \(\varphi_{y\eta}\) arbitrarily
close to identity with all fixed derivatives bounded. Put
\[
 \begin{split}
 z(v,\eta)&=(2\pi h)^{-m/2}\int e^{-i\varphi(v,y,\eta)/h}
                  a_0(v,y,\eta)V(v,y)\,dy,\\
 U z(v,y)&=(2\pi h)^{-m/2}\int e^{i\varphi(v,y,\eta)/h}
                  a_1(v,y,\eta)z(v,\eta)\,d\eta .
 \end{split}
\]
Take \(a_0=1,\ a_1=|\det\varphi_{y\eta}|\) on the relevant region with smooth slightly
enlarged supports. Then
\begin{equation}\label{eq22}
 \|z\|_{H^1_vL^2_\eta}\ll1,\qquad V=Uz+O_{H_h^j}(h)
\end{equation}
for any fixed \(j\), with \(H_h^j\) using \(h\)-scaled derivatives. The transforms on
slices are bounded on \(L^2\) since integration by parts in the product with the adjoint
bounds its kernel by \(C_D h^{-m}(1+|y-y'|/h)^{-D}\) by the invertible mixed derivative.

Differentiating the analysis transform with \(hD_v\), the phase term cancels the principal
symbol from the equation for \(V\). Composition in the \(y\) variables has phase
\((y-y')\xi'-\varphi(v,y,\eta)\), with nondegenerate stationary point
\(y=y',\xi'=\varphi_y\). The remainder is \(h\) times a bounded slice transform.

Reconstruction follows by changing \(\eta\) to the average \(y\)-gradient along the
segment from \(y'\) to \(y\). The Jacobian cancels at \(y=y'\). The remaining error is
\(O(h)\) also after scaled derivatives by compact frequency support. This proves
\eqref{eq22}.

Let \(\theta=h^t\) and use a smooth partition \(\psi_I(\eta)\) by cubes of side comparable
to \(\theta\), centres on a mesh \(\theta\), bounded overlap and derivative costs
\(O_j(\theta^{-j})\). Write \(\eta=\eta(v,y,\xi')\) for the inverse of \(\varphi_y\). For
\(V_I=U(\psi_I z)\) the reconstruction just described gives
\begin{equation}\label{eq23}
 V_I=\operatorname{Op}_h\!\left(B_0(x,\xi)\psi_I(\eta(x,\xi'))\right)\phi
                   +O_{H_h^j}(h^{1-4t}),
\end{equation}
where \(B_0\) is the original symbol and \(\operatorname{Op}_h\) uses left quantization.
Indeed the changed amplitude has the derivative bounds of the \(h^{2t}\) calculus and the
principal restriction to the diagonal is as displayed. Smooth density factors are included
in the amplitudes. To bound each principal operator uniformly on \(L^\infty\), use the
absolute kernel bound
\[
 C_D h^{-1}(\theta/h)^m
 (1+|v-v'|/h+\theta |y-y'|/h)^{-D}.
\]
This follows by scaling the tangential support around \(\varphi_y(v,y,\eta_I)\) by
\(\theta\) and integrating by parts. Combining \eqref{eq21}, \eqref{eq23} and scaled
Sobolev embedding gives
\[
 \|V_I\|_\infty\ll h^{-m/2+b},
 \qquad 1-4t-n/2\ge -m/2+b .
\]

\subsection{Nearly parallel products}\label{sec7.2}

Further split the principal operator in \eqref{eq23} by a smooth mesh-\(\theta\) partition
in \(Y=\varphi_\eta(v,y,\eta)\), with masks \(\zeta_j\). Denote the resulting phase-space
cutoffs by \(B_{Ij}\), and \(W_{Ij}=B_{Ij}\phi\). Both \(Y\) and \(\eta\), pulled back by
the inverse mixed gradient, are constant under the characteristic flow of \(\xi_v-q_0\),
by differentiation of the eikonal equation. On the spatial support of \(W_{Ij}\),
\(\varphi_\eta(v,y,\eta_I)\) is within \(O(\theta)\) of the mesh centre. For fixed
\(\eta_I\) the curves of constant \(\varphi_\eta\) are geodesics, parametrized by \(v\),
since their velocities are \(-\partial_{\xi'}q_0\). Thus these supports are in tubes of
radius \(O(\theta)\) and have bounded overlap in \(j\) for each \(I\).

We claim
\begin{equation}\label{eq24}
 \sum_{I,j}\|W_{Ij}\|_Q^2\ll h^{-2/Q},\qquad
 \sup_{I,j}\|W_{Ij}\|_Q\ll h^{-1/Q}\nu^{-t\tau}.
\end{equation}
For a compactly supported \(w\) in the chart the unit spectral cluster theorem~\cite{S} gives
\[
 \|w\|_Q\ll h^{-1/Q}\big(\|w\|_2+h^{-1}\|(-h^2\Delta-1)w\|_2\big).
\]
Indeed, use unit intervals of \(P=\sqrt{-\Delta}\), Cauchy--Schwarz with the squared
weight \(1+h^{-2}(h^2 P^2-1)^2\), and the sum of the cluster factors squared divided by
that weight. Up to \(2/h\) this sum is \(O(h^{-2/Q})\) by the inverse-square sum about
\(1/h\), and above \(2/h\) it is \(O(h^{-2}\sum_{k>2/h} k^{2/Q-4})\).

The two \(L^2\) terms for \(W_{Ij}\) are bounded by norms of operators applied to \(\phi\)
with uniformly bounded symbols on the enlarged phase boxes, up to \(O(h^{1-12t})\) per
box. For the commutator divided by \(h\), the principal Poisson bracket differentiates
only \(B_0\) on the cosphere. Off it, factor the quadratic symbol as a smooth nonvanishing
factor times \(\xi_v-q_0\). The extra terms differentiating the masks are multiples of
\(|\xi|_g^2-1\), with coefficients of size \(O(\theta^{-1})\) and the corresponding scaled
derivative bounds. Composing those coefficients on the right with \(-h^2\Delta-1\)
eliminates the principal term on \(\phi\). Since the right factor has a fixed smooth
symbol on the frequency patch, composing the \(O(\theta^{-1})\) coefficient with
\((-h^2\Delta-1)\) costs just one more derivative of the coefficient and leaves an \(L^2\)
operator remainder \(O(h\theta^{-2})=O(h^{1-2t})\ll O(h^{1-12t})\).
The second-order remainder in the commutator is \(O(h^{2-8t})\) before division by \(h\),
by the calculus of Section~\ref{sec6}. Thus both errors fit the stated bound.

Squaring and summing is controlled by the bounded overlap of the principal boxes. More
precisely, compose each operator with its adjoint in the order \(B^*B\), sum the symbols,
and use the \(L^2\) symbol bound. There are \(O(\theta^{-2m})\) boxes and even the sum of
all the errors is \(O(h^{1/2})\). Each individual norm is \(O(\nu^{-t\tau})\) by
\eqref{eq17}, since the input may be restricted to the enlarged tube, with \(O(h^\infty)\)
tails by integration by parts at distance \(\gtrsim\theta\). This proves \eqref{eq24}.

Call a pair \((I,J)\) near when its centres are at distance at most \(C_0\theta\) with a
sufficiently large fixed \(C_0\). Put \(N_0=\sum_{\mathrm{near}}V_I V_J\). Since
\(1<r\le2\), we have
\begin{equation}\label{eq25}
 \|N_0\|_r\ll\left(\sum_I\|V_I\|_Q^Q\right)^{1/r}+O(h^{-2/Q+1/4})
       \ll h^{-2/Q}\nu^{-t\tau (Q-2)/r}.
\end{equation}
To prove the first inequality, replace \(V_I\) by the principal terms of \eqref{eq23}. The
error in \(L^Q\) per term is \(O(h^{1-4t-n/(n+1)})\) by scaled Sobolev embedding. In
\eqref{eq25} the Fourier tails of the principal terms are negligible, as we show below.
Relative to \(h^{-1/Q}\) the error per term is \(O(h^{1/2-4t})\), as
\(1-n/(n+1)+1/Q=1/2\). Each principal term has norm \(O(h^{-1/Q})\) by the spatial overlap
and \eqref{eq24}. There are \(O(\theta^{-m})\) near pairs. Hence the replacement errors,
including their products, are \(O(h^{-2/Q+1/4})\) by \((m+4)t<1/4\), and may be absorbed
in the last bound.

To verify the summation, at fixed \(v\) use \(y\)-boxes of side \(\theta\) and a smooth
enlarged cutoff equal to one on each. The tangential frequencies in the semiclassical
Fourier transform of each cutoff product are within \(C\theta\) of
\(2\varphi_y(v,y_0,\eta_I)\) modulo rapid tails, with \(y_0\) the box centre. Indeed the
two left symbols give that bound on the sum of the two input frequencies. Outside a
sufficiently enlarged ball, integration by parts in \(y\) at distance \(D_1\ge C\theta\)
costs \(O_j((h/(\theta D_1))^j)\), which absorbs every polynomial loss from input and
output integration and counting.

Smooth multipliers equal to one on the balls have bounded overlap by the inverse mixed
derivative and bounded degree of near pairs. Summing their outputs on separate inputs maps
\(\ell^1(L^1)\) to \(L^1\) by uniform kernel integrability, and \(\ell^2(L^2)\) to \(L^2\)
by Plancherel. Interpolate at \(r\), integrate in \(v\), and sum boxes by bounded overlap.
To spell out the resulting inequality, let \(\widetilde V_I=\sum_j W_{Ij}\)
and write \(I\sim J\) for a near pair. Up to the rapid tails,
\[
 \left\|\sum_{I\sim J}\widetilde V_I\widetilde V_J\right\|_r^r
 \ll \sum_{I\sim J}\|\widetilde V_I\|_Q^r\|\widetilde V_J\|_Q^r
 \ll \sum_I\|\widetilde V_I\|_Q^Q .
\]
The first inequality uses H\"older's inequality with \(2r=Q\), and the
second uses the uniformly bounded number of partners of \(I\).

Finally the spatial overlap in \(j\) and \eqref{eq24} give
\[
 \sum_I\|\widetilde V_I\|_Q^Q
 \ll \left(\sup_{I,j}\|W_{Ij}\|_Q\right)^{Q-2}
       \sum_{I,j}\|W_{Ij}\|_Q^2
 \ll h^{-1}\nu^{-t\tau(Q-2)}.
\] This proves \eqref{eq25}, with the same conclusion for the actual \(V_I\).

\subsection{Separated directions}\label{sec7.3}

Use the square, whose absolute value is \(|Uz|^2\), to keep the two tangential frequencies
additive. For \(F_0=(Uz)^2-N_0\) we have
\begin{equation}\label{eq26}
 \|F_0\|_\ell\ll h^{-m+n/\ell}\theta^{-6N},\qquad
    \|F_0\|_\infty\ll h^{-m+2b}\theta^{-2m}.
\end{equation}
The second follows from the individual supremum bounds. For the first fix a separated pair
with centre distance \(\Delta\gtrsim\theta\). Initially replace \(\psi_I z,\psi_J z\) by
\(v\)-independent inputs of bounded \(L^2\) norm on the same cubes. The data in
\eqref{eq22} vanish near the left endpoint by the compact cutoffs. The general case
follows by writing each input as the integral of its \(v\)-derivative up to \(v\), and
using Minkowski, Cauchy--Schwarz on the bounded time interval and \eqref{eq22}. The
indicators arising this way simply restrict the output.

Put \(Y=\varphi_\eta(v,y,\eta_I)\), \(\eta=\eta_I+\Delta u\), and subtract the common
phase \(\varphi(v,y,\eta_I)\) from each. Taylor expansion gives \(\Delta Y\cdot
u+\Delta^2\Psi(v,Y,u)\), with uniformly smooth \(\Psi\) on bounded \(u\)-sets. In cells
\(Y=\Delta(k+X)\), absorb the linear term in \(k\) into the data. At frequency
\(\Lambda=\Delta^2/h\) the phase is \(X\cdot u+\Psi(v,\Delta(k+X),u)\) with separated
input sets.

We check the uniform hypotheses of \cite[Theorem~3.3, (3.8)--(3.9)]{BS}. With
\(B=(\partial_Y y)^t\), the mixed matrix is \(B\varphi_{y\eta}\) up to the transpose
convention, uniformly close to identity on sufficiently short patches. The spatial
gradient coordinate is \(w=B(\varphi_y-\xi_0)/\Delta\), \(\xi_0=\varphi_y(v,y,\eta_I)\).
The time derivative as a graph in \(w\) is
\[
 \Delta^{-2}\left[q_0(v,y,\xi_0+\Delta B^{-1}w)-q_0(v,y,\xi_0)
                    +\Delta(\partial_v y|_Y)\cdot B^{-1}w\right].
\]
Its Hessian \(H_0=(B^{-1})^t(q_0)_{\xi'\xi'} B^{-1}\) is uniformly definite. The two
gradients of this graph differ by a vector \(D_2\) bounded away from zero by definiteness
and the mixed derivative. For either mixed matrix \(B_1\), \(|\langle
B_1D_2,B_1^{-1}H_0^{-1}D_2\rangle|\gg |D_2|^2\) by closeness to identity.

Input masks are in the data. Operator cutoffs on the rescaled supports can be smooth on
fixed small patches, after a bounded subdivision. All required derivatives are bounded,
including those in \(v\), by the Taylor formula. Thus the cited theorem gives
\(\Lambda^{-n/\ell}\) times the two data norms, since \(\ell>(n+2)/n\). Including the two
normalizations, \(L^2\) input scaling and the output Jacobian, the cost per cell is at
most
\(C h^{-m}\Delta^m\Delta^{m/\ell}(h/\Delta^2)^{n/\ell}\).
There are \(O(\Delta^{-m})\) cells and \(O(\theta^{-2m})\) pairs. Even dropping the
positive powers of \(\Delta\) costs at most \(\theta^{-3m-2n/\ell}\), which gives the
first estimate in \eqref{eq26} since \(3m+2n/\ell<6N\).

Interpolating \eqref{eq26} at \(r\) gives
\[
  \|F_0\|_r\ll h^{-2/Q}
        \nu^{-2b(1-\ell/r)+6Nt}.
\]
Here \(m-n/r=2/Q,\ 1-\ell/r=1/(n(n+1))\). Since \(1-1/r=2/N\), the two savings after
taking square roots, in the order \eqref{eq25}, \eqref{eq26}, are
\[
    g_{\mathrm{near}}=2t\tau/N,\qquad
    g_{\mathrm{far}}=b/(nN)-3Nt .
\]
The first is \(20\delta_n\). The second exceeds \(0.97b/N^2>\delta_n\). For fixed
\(b,\tau\) these two affine estimates balance at \(t/b=1/[nN(3N+2\tau/N)]\). The smaller
choice following \eqref{eq2} suffices and makes all symbol errors negligible. The
\(O_{H_h^j}(h)\) term of \eqref{eq22} costs \(O(h^{1-n/(n+1)})\) in \(L^Q\). This proves
\eqref{eq1} by adding the finitely many patches. In particular the upper-branch
interpolation plays no part in obtaining the critical bound.

\section{Congruence quaternion quotients in dimension three}\label{sec8}
Our earlier argument for principal congruence quaternion quotients
\cite[Theorem~D and Section~16]{PW} uses Hecke operators defined by
generators of prime ideals. Here we adapt the return counts to the
even spheres for the norm-one group. This gives the two inputs of
Section~\ref{sec7} at a general fixed congruence level and makes no
assumption of an index-two real subfield. For a single eigenvalue pattern in dimension three,
\cite[Theorem~D]{PW} allows any saving less than \(1/(1600 b_F)\)
under its hypotheses. Thus \eqref{eq27} is a complementary bound, with no
numerical improvement in the common setting.

\begin{theorem}\label{thm:three}
Let \(F\) have exactly one complex place. Fix a quaternion division
algebra over \(F\) ramified at every real place.
Let \(M\) be a compact congruence quotient attached to this algebra,
and let \(\phi\) be an \(L^2\)-normalized Laplace eigenfunction
satisfying the unramified spherical Hecke eigenconditions for the
norm-one group. With \(b_F=[F\bar F:F]\) in the distinguished
complex embedding, one has
\begin{equation}\label{eq27}
 \|\phi\|_{L^4(M)}\ll_M\nu^{1/4-\delta_3},
 \qquad \delta_3=\frac{1}{800000\,b_F}.
\end{equation}
\end{theorem}

We take
\[
 s_*=\frac1{100},\quad \tau_3=\frac1{50},\quad b_3=\frac1{50b_F},
 \quad t_3=\frac{b_3}{150}.
\]

\paragraph{Amplification on the tree.} Pass to a fixed congruence cover as in
Section~\ref{sec4}, using strong approximation for the norm-one group~\cite{PR,Voight}.
Choose one prime of \(F\) above each rational prime in \([L,2L]\) splitting completely in
a fixed normal closure and avoiding bad primes. At such a prime of norm \(q\), use the
tree of homothety classes of rank-two lattices, with \(q+1\) neighbours. The spheres of
radii \(2,4\), divided by \(q,q^2\), give the norm-one operators \(H_1,H_2\). The even
spheres are single compact orbits by elementary divisors and diagonal unit correction.
Counting paths in the tree gives
\[
               H_1^2=H_2+(1-1/q)H_1+(1+1/q)I .
\]
For instance a vertex at distance two has \(q-1\) common distance-two neighbours with the
origin. The tree description follows by reducing a primitive lattice modulo the
uniformizer and observing that a vertex off the origin has a unique neighbour one step
closer, by its elementary divisors.

Thus one of the two eigenvalues has modulus at least \(1/3\). Sum these operators with the
sign of the selected eigenvalue, writing \(A_L\) for the sum and \(P_0\asymp L/\log L\)
for the number of primes. Its eigenvalue has modulus at least \(P_0/3\). In \(A_L^2\) the
scalar coefficient is \(O(P_0)\). All other terms are normalized sphere products of radii
\(2j_v\), \(\sum j_v\le4\), with bounded coefficients and \(O(P_0^2)\) terms counted with
multiplicity.

To see boundedness at a repeated prime, for radii \(a,b\) and terminal distance \(c>0\),
the intermediate vertex branches from the joining path at a fixed vertex with branch
length \((a+b-c)/2\), giving \(O(q^{(a+b-c)/2})\) choices. At distance zero use the degree
of a sphere. Different primes act independently by strong approximation as in
\eqref{eq15}.

\paragraph{Two return counts.} For an individual nonscalar product set \(\mathfrak
d=\prod_v\mathfrak p_v^{j_v}\), \(D_0=\mathrm{N}\mathfrak d\le(2L)^4\). Its lifts have
coefficient \(D_0^{-1}\). They are rational norm-one quaternions with denominator dividing
\(\mathfrak d\) in fixed order coordinates up to fixed denominators. This is just the
local elementary divisor condition, imposing integral norm-one conditions at other places,
with the representatives supplied by strong approximation. On compact sets of the group
there are \(O_M(D_0^2)\) lifts, by the sphere sizes and bounded multiplicity from the
fixed discrete group. In periodizing on the quotient we retain all representatives meeting
the fixed compact lift regions. Their number per coset is bounded. As \(u\to0\) we use the
following two counts.

\begin{itemize}
\item If \(L^{16b_F}u=o(1)\), only \(O_M(1)\) of these lifts send a given point within
\(O(u)\) of another given point on compact sets.
\item If \(L^{16}u^2=o(1)\), only \(O_M(1)\) send a given line within \(O(u)\) of another
given line in smooth coordinates on compact sets of lines.
\end{itemize}

For the first assertion take two lifts and their relative element. Its trace \(s\) has
denominator dividing a fixed ideal times \(\mathfrak d^2\). Its conjugates are bounded by
compactness at the other places, and \(s\) is \(O(u)\) from real since the relative
element is within \(O(u)\) of a conjugate of \(\mathrm{SU}(2)\). This last implication
follows by smooth local sections of the transitive action, on compact sets. The norm of
the denominator of \(s-\bar s\) in \(F\bar F\) is \(O_M(D_0^{4b_F})\). The product formula
forces \(s=\bar s\).

Any varying denominator in \(F\cap\mathbb R\) would extend to at least two primes of \(F\)
by complete splitting, while just one of them was used. Thus only fixed denominators
remain and there are boundedly many traces. For two sufficiently close lifts the trace
must be 2, and a norm-one quaternion of trace 2 in a division algebra equals 1 by
Cayley--Hamilton. Fixed compact packing proves the assertion.

For the second, first separate orientations, then divide on the left by a fixed member.
All ratios are within \(O(u)\) of the same abelian oriented line stabilizer, conjugate to
the diagonal group in \(\mathrm{SL}_2(\mathbb C)\). Pairwise additive commutators have
coordinates of size \(O(u)\), bounded at the other embeddings, and denominators dividing
fixed multiples of \(\mathfrak d^4\). Commutation follows from the product formula because
the distinguished complex pair contributes \(O(u^2)\) to the absolute norm and the varying
denominator has norm at most \(D_0^4\).

Unless all ratios are central they lie in a quadratic field over \(F\), the centralizer of
a noncentral element (diagonalize over an algebraic closure). The ratios and inverses have
denominator dividing a fixed multiple of \(\mathfrak d^2\) in the field, by their integral
characteristic polynomials after clearing these denominators. The number of possible
fractional ideals is bounded since the number and exponents of prime divisors are bounded.

Two elements generating the same ideal differ by a unit with all conjugates bounded,
because the normalized matrices and inverses are bounded at infinity. There are boundedly
many such units even as the field varies, by bounded degree and the elementary symmetric
functions. This proves the two counts.

\paragraph{The tube estimate.} For a tube in \eqref{eq17}, take
\(L=\nu^{s/20},\ u=\nu^{-s/2}\). Work on a single short lift of the tube, subdividing into
boundedly many pieces as necessary, and set \(w=\phi\,1_{\mathrm{tube}}\) on that piece.
Cauchy--Schwarz gives
\[
 \|w\|_2^4 \le 9 P_0^{-2}\langle A_L^2 w,w\rangle.
\]
A close line costs \(\|w\|_2^2\) per lift. Other intersections are in balls of radius
\(O(R/u)\) by the Klein model and cost \(O(R/u)\) by \eqref{eq18} and Cauchy--Schwarz,
also for the transported factor. Consequently
\[
 \|w\|_2^4\ll (P_0^{-1}+L^{-1})\|w\|_2^2+ L^4 R/u .
\]
Here \(L^{16}u^2=\nu^{-s/5}\) and \(L^4R/u=\nu^{-3s/10}\). Thus \(\|w\|_2\ll
P_0^{-1/2}+(L^4R/u)^{1/4}\ll\nu^{-s/50}\), proving \eqref{eq17} with \(\tau_3\).

\paragraph{The pointwise estimate.} Take \(L=\nu^{1/(24 b_F)},\ u=\nu^{-3/4}\). Use a real
radial convolution \(B\) supported in a small fixed ball with multiplier \(2\int
b(v)\cos(\mu v)\cos(\xi v)\,dv\), where \(b\) is even smooth compactly supported near zero
with integral one. The multiplier tends to 1 at \(\xi=\mu\). The kernel with even
transform \(g\) is \(-g'(r)/(2\pi\sinh r)\). To verify this, integrate against \(\sin(\xi
r)/(\xi\sinh r)\), the normalized radial ODE solution, with volume \(4\pi\sinh^2r\,dr\).
Integration by parts gives the Fourier multiplier. Squaring corresponds to convolution of
transforms by the spherical mean identity and Fourier uniqueness.

Thus \(B^2\) has kernel \(O(\nu^2)\) everywhere and \(O(\nu/r)\) for positive bounded
\(r\), since the first two derivatives of the convolved transform are \(O(\nu),O(\nu^2)\)
and the first vanishes at zero. Apply Cauchy--Schwarz to the row of \(A_L B\). The squared
row norm is the diagonal of \(A_L^2 B^2\) by symmetry and commutation. The point count
gives
\[
   |\phi(x)|^2\ll \nu^2(P_0^{-1}+L^{-1})+L^4\nu/u .
\]
Here \(L^{16b_F}u=\nu^{-1/12}\), and the last term costs at most \(\nu^{23/12}\). This
proves \eqref{eq21} with \(b_3\).

\paragraph{The critical exponent.} To use Section~\ref{sec7} with the larger \(t_3\), note
that \(t_3\le1/7500\), \((2m+12)t_3<1/2\), \((m+4)t_3<1/4\), and \(9s_*<1\). These give
all the symbol and summation margins. At \(r=2,\ell=11/6\) the savings after taking square
roots in \eqref{eq25} and \eqref{eq26} are respectively
\[
          t_3\tau_3/2=1/(750000 b_F),\qquad
          b_3/12-12t_3=b_3/300 .
\]
Both exceed \(\delta_3\) in \eqref{eq27}, which proves Theorem~\ref{thm:three}.

\section{Triality in dimension seven}\label{sec9}

We treat a transitive action on the three outer nodes of \(D_4\) without putting a
simultaneous height on three different neighbour graphs. We mark an orbit of a connected
stabilizer. At a split finite place we estimate the compression of four even powers of a
single adjacency operator to that orbit. The possible large group in the point case is
\(G_2\). Its invariant vectors require the leading multiplicity of a fourth moment.

In this section \(G\) is the simply connected \(F\)-group with absolute type \(D_4\) and
the indicated transitive diagram action. It is \(F\)-anisotropic by cocompactness. We use
the classical structure theory of reductive groups, in characteristic zero, including
triality~\cite{Bor,KMRT,SV}. We detail below the rational approximation, uniformity in the
varying stabilizer, and the local estimates. The analytic argument of
Sections~\ref{sec5}--\ref{sec7} will be unchanged.

\subsection{A rational mark}\label{sec9.1}

Use \(V=\operatorname{End}_F(\mathfrak g)\), of dimension \(d=784\), with the action by
conjugation of the adjoint representation. At the distinguished embedding identify
\(\mathfrak g\) with \(\bigwedge^2\mathbb R^8\) by the Lorentz form. Replace each
projector \(P\) in Section~\ref{sec3} by
\[
             \mathscr D(P)(u\wedge v)=Pu\wedge v+u\wedge Pv .
\]
This linear map of endomorphisms is equivariant and injective because the coefficients
with just one changed basis index recover the off-diagonal entries, and the sums of two
diagonal entries determine each entry. It has a bounded linear inverse on its range. Thus
all the archimedean geometry in Sections~\ref{sec5}--\ref{sec6} still applies.

Use only the linear construction of Section~\ref{sec3} through \eqref{eq14}, without its
trace conditions. Call the common kernel \(W\subset V\), its ordered basis \(\mathbf v\),
and the identity component of its pointwise stabilizer \(H_0\subset G\). This is a
connected reductive group. Its unipotent radical would be defined over \(F\) in
characteristic zero, whereas an anisotropic group has no nontrivial \(F\)-unipotents.

\paragraph{An exact idempotent.} The approximation in \eqref{eq14} has an algebraic
consequence. Over an algebraic closure, \(W\) contains \(\mathscr D(P')\) for a
self-adjoint idempotent of the same rank \(a=1\) or 2 in the chosen eight-dimensional
representation. Here is the quantitative justification. Choose a fixed splitting field
\(E/F\) of degree at most \(24!\) by taking a regular element of the Lie algebra over
\(F\) with distinct nonzero root values, and splitting the 24 nonzero eigenvalues of its
adjoint action. Such elements form a nonempty open set. The centralizing maximal torus
then splits because the roots span the rational character space and all roots are fixed.

Choose the diagram identification over the splitting field with the desired vector
representation over \(\mathbb C\). The remaining change at the distinguished embedding is
a fixed inner conjugacy. In the resulting coordinates the unknown \(P'\) has 64 entries.
Impose self-adjointness, idempotence, trace \(a\) and the generating linear rows for \(W\)
applied to \(\mathscr D(P')\). At the given bounded complex matrix the residuals are
\(O_M(L^{-E_i})\) by construction (using the actual rows, before solving). The
coefficients have joint height over \(E\) at most \(O_M(H^{24!d})\).

If inconsistent, discard identically zero equations and raise nonconstant linear and
quadratic equations to the fourth and second powers, respectively. A nonzero constant
equation is excluded directly by the size of its residual and height. The effective
Nullstellensatz~\cite{K} gives a representation of 1 by these fourth-degree equations with
product degrees at most \(4^{65}\). This generous bound avoids any quadratic-degree
exception.

Solve the coefficient system by a nonsingular minor, setting surplus variables to zero. It
has at most \(B=(4^{65}+65)^{64}\) rows, with entry list of height \(\ll_M
H^{4\cdot24!d}\). The bounds on determinants in Section~\ref{sec3} give coefficients of
size \(\ll_M H^{10\cdot24!d B}\) at the chosen embedding. But \(E_i/A^i\ge
C^{d+4}>100\cdot24!d B\). Evaluation at the bounded approximate solution gives \(1=o(1)\),
a contradiction. The same argument is valid with any fixed change of basis.

By the diagram action the analogous assertion holds in \emph{each} of the three
eight-dimensional representations, since \(W\) is defined over \(F\). Each action on
\(\mathfrak g\) used here is the exterior-square identification for that representation.
In particular \(H_0\) preserves a nondegenerate \(a\)-plane in each representation.

\paragraph{The two stabilizers.} Work over an algebraic closure.

\begin{itemize}
\item For a point, connectedness implies that \(H_0\) fixes a nonisotropic vector in the
vector and in one spin representation. Their common stabilizer has identity component
\(G_2\) with the eight-dimensional representation \(1\oplus 7\). By the classical triality
description~\cite{SV}, in the split octonions \(\mathrm{Spin}_8\) is the group of related
triples of norm isometries, with the three projections the three orthogonal
representations. Fixing the two input units forces the three maps to agree and to be an
automorphism of multiplication. For arbitrary inputs \(u,v\) of norm one, replace the
multiplication by \(x*y=(x/v)(u\backslash y)\), with right and left division in the
composition algebra. Its identity is \(uv\), its norm is multiplicative and it is again
the split unital octonion algebra over the algebraic closure. A related triple fixing
\(u,v\) acts by its output on this algebra, and conversely an automorphism determines the
other two maps by conjugating by the right and left multiplications. Thus the stabilizer
description and the weights are independent of the pair. Nonzero norms can first be scaled
to one.
\item For a line, the preserved nondegenerate two-plane in a half-spin representation
gives two isotropic lines in perfect duality fixed projectively by \(H_0\). Their Levi
subgroup in vector coordinates preserves a decomposition \(U\oplus U^*\) into
complementary isotropic four-spaces. Indeed, under the \(D_4\) diagram symmetry the
parabolic of an isotropic vector line becomes a maximal-isotropic-space parabolic and the
opposite becomes its opposite. Their intersection acts by \(\mathrm{GL}(U)\) on this
decomposition, up to central isogeny. The preserved two-plane in the vector representation
likewise has two isotropic lines. Connectedness makes each invariant. At least one
projection of it into \(U\) or \(U^*\) is nonzero. Complete reducibility now puts the
image of \(H_0\) in a block \(\mathrm{GL}_1\times\mathrm{GL}_3\).
\end{itemize}

\paragraph{Comparison of root sums.} Write \(\rho_J\) for the half-sum of positive roots
of a group \(J\), evaluated in the dominant chamber of the argument. For a cocharacter of
\(H_0\) let \(\lambda\) be its \(G\)-dominant representative with absolute coordinates
\(t_1\ge t_2\ge t_3\ge t_4\ge0\). Thus \(\rho_G(\lambda)=3t_1+2t_2+t_3\). In the block
case the positive root sum of \(H_0\) is at most \(2(t_1+t_2)\) since its Lie algebra is a
submodule of the block Lie algebra, whose positive evaluations sum to twice the difference
of the largest and smallest of three weights.

For \(G_2\), in the seven-dimensional representation the nonzero weights are the three
weights of the long-root \(\mathrm{SL}_3\) and their negatives. We can write the three
evaluations as \(a+b,-a,-b\), \(a\ge b\ge0\), after permutation and simultaneous negation.
Hence
\begin{equation}\label{eq28}
 \lambda=(a+b,a,b,0),\quad
 \rho_G(\lambda)=5a+4b,\qquad 2\rho_{G_2}=6a+4b .
\end{equation}
Indeed the six positive root values are \(a+b,a,b,2a+b,a+2b,a-b\). Here \(a,b\) are
integers, independent of the earlier rank notation. A proper connected reductive subgroup
has at most three positive roots. Indeed in rank two its roots are a proper subsystem of
\(G_2\) and the length ratio excludes \(B_2\). In lower rank there is at most one. The sum
of the largest three displayed evaluations is \(4a+4b\). Inclusion of Lie algebras bounds
the sum also on nonregular cocharacters. Consequently
\begin{equation}\label{eq29}
 2\rho_{H_0}(\xi)\le\rho_G(\lambda)
                  \quad\text{unless }H_0\text{ is the full }G_2.
\end{equation}

\subsection{Uniform good reduction and the orbit of the mark}\label{sec9.2}

We explain why estimates using \(H_0\) can be made uniformly for \(\gg_M L/\log L\) primes
although the tuple varies. Use the affine parameter spaces of tuples of at most \(d\)
elements of \(V\), with their stabilizers cut out by the action equations. The following
elementary spreading argument only needs bounded powers of \(H\) with constants allowed to
depend on the fixed arithmetic data.

\paragraph{Spreading out the stabilizer.} On each irreducible parameter variety over
\(F\), consider the stabilizer at its generic point. Over a finite extension of the
function field its identity component, when reductive, is isomorphic to a fixed split
Chevalley group, and the full stabilizer is the disjoint union of finitely many
translates. A maximal torus of the component can be placed in the standard maximal torus
of the ambient split group by a further conjugation over a finite extension. Record the
integral matrix of its torus inclusion. These statements involve finitely many morphisms
of affine varieties, their inverses onto the stated images, the conjugating element, the
translates and the identities of group laws. They hold over a finite \'etale cover of a
nonempty open subset.

To construct it, take a primitive element for the finite extension, invert its
discriminant and the finitely many denominators of the equations and inverse morphisms,
and shrink the base by the norms of these denominators. For example equality with the
disjoint union is an isomorphism of coordinate rings. Checking both compositions on
generators requires only finitely many ideal membership identities, which clear
denominators as well. This also spreads the closed embedding of the component.

In the nonreductive generic case one may shrink to an open with no reductive stabilizer by
testing the trace pairing on the Lie algebra in a faithful representation. Use a
constant-rank minor of the infinitesimal action to give a basis. The trace pairing is
nondegenerate for a reductive algebraic Lie algebra in characteristic zero, by the weight
decomposition on a torus and the simple factors. A unipotent radical lies in its kernel,
using the invariant filtration with trivial radical action on successive quotients. In
characteristic zero the stabilizers are smooth.

Noetherian induction on the remaining closed subsets gives finitely many such
descriptions. Clearing constants extends the descriptions over the integers away from a
fixed finite set. Only the reductive strata containing our characteristic-zero parameters
need be used.

At a tuple of height \(\ll H^{2d^2}\), each of the finitely many required nonzero
functions, using affine charts on its stratum, has numerator and denominator ideals of
norm \(\ll_M H^{O_M(1)}\). Exclude the primes of these ideals and of the tuple
denominators. This costs \(O_M(1+\log H/\log L)\) primes in the interval. At every
remaining base-split prime, the tuple extends to the same chart over the local integers.
The \'etale cover splits over an unramified extension by lifting a point of its finite
residue fibre. The closed stabilizer has smooth reductive identity component over the
integers there and descends with its identity component by uniqueness. Thus
\(K_H=H_0(F_v)\cap K_G\) is hyperspecial, and over the unramified extension the torus
inclusions above are in integral positions.

We can and do require in addition a self-adjoint nonscalar endomorphism fixed by \(H_0\)
in the natural eight-space over the extension, integral with nonscalar reduction. To see
this directly, on a finite stratification the property of admitting the idempotent of
Section~\ref{sec9.1} is constructible by elimination~\cite[Theorem~1.8.4]{EGA}. On each
irreducible piece where it holds generically choose a solution over a finite extension and
spread its coordinates and its invariance just as above. The rank, strictly between 0 and
8, persists at large primes by its trace. Include all diagram choices in this finite
procedure. This argument uses no prime-distribution assertion for a varying splitting
field.

\paragraph{Cartan labels and degrees.} By the unramified Cartan decomposition~\cite{T},
the \(K_H\)-double classes are parametrized by dominant cocharacters defined over the
local field of a maximal split torus (viewed in an unramified maximal torus). Their degree
is
\begin{equation}\label{eq30}
 \ll q^{2\rho_{H_0}(\xi)},\qquad
       (1+O(q^{-1}))q^{2\rho_{H_0}(\xi)}\quad\text{in the split case}.
\end{equation}
For the measure computation, intersect \(K_H\) with its conjugate by the cocharacter
evaluated at \(\pi\). In the open parabolic cell containing the identity, the opposite
unipotent and Levi factors in the appropriate ordering stay integral. The contracted root
coordinates with positive evaluation \(j\) must lie in \(\pi^j\mathcal O\). The product of
these volume factors is \(q^{-2\rho_{H_0}(\xi)}\), grouping Frobenius orbits over the
unramified extension (an orbit of size \(e\) contributes \(q^{-ej}\)). Equivalently filter
the contracted unipotent by the positive cocharacter weights, so its successive vector
groups have dimensions the numbers of the corresponding absolute roots.

The integral parabolic cell has measure \(1+O(q^{-1})\) by finite-field Bruhat
decomposition. This gives the upper bound on index, and equality to leading order in the
split case since the intersection reduces into the parabolic, as is seen by the
cocharacter weight filtration.

The ambient Cartan label is the \(G\)-dominant image of \(\xi\), as one can check after
unramified extension since the Cartan decomposition of a split group does not change the
labels under such extension. Here one can choose the unramified torus of the Cartan
decomposition inside a Borel over the integers of the unramified model. After a further
unramified extension it is conjugate by an integral point of the subgroup to the split
maximal torus in the spreading argument. Indeed the scheme transporting one maximal torus
to the other is a torsor under the smooth normalizer, has a point over a finite extension
of the residue field by conjugacy there, and that point lifts by smoothness~\cite{SGA}.
The integral positions above therefore justify using \eqref{eq29} for the Cartan label.

There are boundedly many preimages of each label by injectivity on tori and the finite
Weyl group. A group of type \(G_2\) with this good reduction is split, since an unramified
form is quasi-split and the diagram has no automorphism.

\paragraph{The orbit condition.} Use marks \(\gamma H_0(F)\) for \(\gamma\in G(F)\),
recording the tuple \(\gamma\mathbf v\). There are boundedly many marks per tuple by the
component bound just proved. At every selected prime impose the base condition
\begin{equation}\label{eq31}
 \gamma_v\in K_G H_0(F_v).
\end{equation}
At unselected finite places impose just the original denominator conditions on the tuple.
Use the archimedean conditions of Sections~\ref{sec3}--\ref{sec6}, with \(\mathscr D(P)\)
as the embedding. At the prime \(v\) being tested omit \eqref{eq31}. On its even lattice
vertices define the base set for a fixed mark to be
\[
             \mathcal S=\gamma_v H_0(F_v)y_*,
\]
where \(y_*\) is the standard vertex. Membership of \(y_*\) in \(\mathcal S\) is exactly
\eqref{eq31}. A label off this orbit may still be integral. Failure of \eqref{eq31}
distinguishes the prime even in that case. All vertices within eight steps of the orbit
give at the standard vertex denominators of order at most \(K\) for the tuple because
moving eight steps changes vector lattice exponents by at most 8, exterior-square
exponents by at most 16 and endomorphism exponents by at most 32. The spin action on the
Lie algebra is that exterior-square action.

Thus the off-orbit marked sets, tested at one prime at a time with \eqref{eq31} at all
other selected primes, are disjoint and fit the height estimates of Section~\ref{sec3}.
Conditions at the other primes are preserved by \(\Gamma^{(v)}\).

An ineffective finite central kernel can be removed by dividing the rational marks by
\(H_0(F)Z(G)(F)\) since the central part fixes the vertices and \(V\), and contributes no
extra orbit. This convention will be understood.

\subsection{The compressed even moments}\label{sec9.3}

Use \(T\) from Section~\ref{sec2} in the split eight-dimensional vector model at the
chosen prime. Only even powers act on the original type. Let \(\Pi\) be multiplication by
membership in \(\mathcal S\) on the marked space and write
\[
                     M_j=\Pi T^{2j}\Pi,\qquad 0\le j\le4
\]
as operators on the base set. The same description applies when an invariant archimedean
restriction of the form in Sections~\ref{sec5}--\ref{sec6} has been imposed.

Decompose the marks into \(\Gamma^{(v)}\)-orbits. For a representative mark with local
coordinate \(\gamma_v\), write the vertices of \(\mathcal S\) as \(\gamma_v h y_*\),
\(h\in H_0(F_v)/K_H\). The rational stabilizer of the mark acts on the \(h\)-variable by
left multiplication in \(H_0(F_v)\), after conjugation, ignoring central factors acting
trivially. Thus the \(L^2\) space over this mark on \(\mathcal S\) is the right
\(K_H\)-invariant part of the unitary right action on the quotient of the archimedean
section times \(H_0(F_v)\) by that rational stabilizer. Normalize
\(\operatorname{vol}K_H=1\). This follows by integrating over the right compact cosets,
with exactly the path measure of Section~\ref{sec4}.

In particular \(M_j\) is the spherical convolution for \(H_0\) with kernel the value of
\(T^{2j}\) on the corresponding ambient double classes. We restrict the \emph{kernel},
allowing intermediate vertices outside the orbit. Taking powers after compression would
exclude these paths.

For a fixed endpoint with dominant relative position \(\lambda\), positivity and the
Satake transform~\cite{Sat} give
\begin{equation}\label{eq32}
 0\le T^{2j}(y,z)\ll q^{-\rho_G(\lambda)}.
\end{equation}
Indeed work on the full lattice graph for the split \(\mathrm{SO}_8\). Its first step has
minuscule cocharacter \(e_1\). In Satake normalization the transform of its indicator is
\(q^3\sum_{\omega\in W e_1}e^\omega\) since there is no lower dominant weight of that
coset. At the identity of the dual torus the normalized operator has value \(8\). This
parameter is used only to majorize the kernel coefficients. Every double-coset indicator
has nonnegative transform coefficients by the defining integral, and coefficient
\(q^{\rho_G(\lambda)}\) at its leading weight. Apply this to the expansion of the power,
whose value there is \(8^{2j}\). The Satake parameter of \(\phi\) remains unrestricted.
All endpoints satisfy \(\sum_i t_i\le2j\), since the length of the quotient by the
intersection is subadditive along paths. Combining \eqref{eq29}, \eqref{eq30} and
\eqref{eq32} bounds \(\|M_j\|\) by a constant in every case except full \(G_2\).

\paragraph{The noninvariant part.} In the full \(G_2\) case let \(\mathcal I\) be the
subspace invariant under the whole local \(H_0(F_v)\) in the above unitary realization.
Each compressed moment preserves \(\mathcal I\) and its orthogonal complement. On the
latter,
\begin{equation}\label{eq33}
 \|M_j|_{\mathcal I^\perp}\|\ll1.
\end{equation}
Here and below take the right \(K_H\)-fixed vectors when compressing. We supply the matrix
coefficient argument. Inside split \(G_2\) the long roots give a standard split
\(\mathrm{SL}_3\) with the same diagonal torus, on which the seven-dimensional
representation restricts as \(1\oplus3\oplus3^*\). Use the integral split model (all
residue characteristics are sufficiently large). At \eqref{eq28} the three diagonal
valuations can be ordered with spread \(d_0=2a+b\).

Inside this \(\mathrm{SL}_3\) use the abelian unipotent column with entries in the two
extreme rows and the middle column. Its dual is a two-dimensional local vector space. The
extreme two-by-two \(\mathrm{SL}_2(\mathcal O)\) acts transitively on each nonzero shell
of fixed maximum norm.

There is no spectral atom at the origin on \(\mathcal I^\perp\). A vector fixed by this
column is fixed by a long root group. In its root \(\mathrm{SL}_2\) write \(u,u_-\) for
the upper and lower elementary matrices. The product
\(u((c-1)/s)u_-(s)u((c^{-1}-1)/s)\)
tends to \(\operatorname{diag}(c,c^{-1})\) as \(s\to0\) for every nonzero \(c\). Acting on
the fixed vector, its difference in norm from the original vector tends to zero by
unitarity. Thus the vector is fixed by that coroot torus and then by each root group
contracted by some element of that torus, by continuity. This includes the long roots
spanning the \(\mathrm{SL}_3\). Their coroot tori contract all remaining root groups in
one direction or the other. The split simply connected group is generated by its root
groups. The spectral theorem for the abelian column now proves the assertion.

For two \(K_H\)-invariant vectors their spectral measures on each nonzero shell are
uniform, by compact transitivity. The diagonal element acts on the dual, up to a scalar
and permutation, by \((x,y)\mapsto(\pi^{d_0}x,y)\). On an input unit shell the output
valuation increases by \(j_0\in[0,d_0]\) with probability \(O(q^{-j_0})\), by divisibility
of \(y\). On the corresponding output shell the inverse hits the original shell with
probability \(O(q^{-(d_0-j_0)})\), by the first coordinate. The scalar merely shifts the
numbering of the shells.

Restrict each vector by the spectral projections of the two shells and the common
intersection after transport. Cauchy--Schwarz bounds this part of the coefficient by
\(O(q^{-d_0/2})\) times the two shell norms. Sum first over the input shells at fixed
\(j_0\) by Cauchy--Schwarz and then over \(j_0\). This bounds the normalized spherical
average by \(O((d_0+1)q^{-a-b/2})\). Since the excess in \eqref{eq28} is \(a\),
\eqref{eq30} and \eqref{eq32} give \eqref{eq33}.

\paragraph{The invariant part.} On \(\mathcal I\) the kernel acts by its row sum. We have
\begin{equation}\label{eq34}
 M_1=(q+O(1))I,\qquad M_2\ge (2-O(q^{-1}))q^2 I,\qquad
                       \|M_4\|\ll q^4.
\end{equation}
Indeed \(\sum t_i=2(a+b)\), so the moment of index \(j\) costs \(O(q^j)\) by \eqref{eq28},
\eqref{eq30}, \eqref{eq32}. For \(j=1\) the only nonzero position is
\(\theta_0=(1,1,0,0)\), coming from \(a=1,b=0\). It has degree \((1+O(1/q))q^6\) in
\(G_2\) and ambient coefficient \((q+1)q^{-6}\) by \eqref{eq8}, apart from the separate
identity contribution \(O(1)\).

For the lower bound use the position \(2\theta_0\) of degree \((1+O(1/q))q^{12}\) in
\(G_2\). For an explicit path count choose a hyperbolic subspace \(E\oplus E^*\) with
\(E\) of dimension two. Fix the complement and take successive lattices \(B\oplus B^\vee\)
in this subspace, where \(B\) runs from \(\mathcal O^2\) to \(\pi^{-2}\mathcal O^2\) along
a full chain of index-\(q\) enlargements. Here \(B^\vee\) is its dual in \(E^*\). These
are distinct paths to the prescribed position, and by the ambient Cartan symmetry they
count at any such endpoint.

The number of chains in \((\mathcal O/\pi^2)^2\) is \((q+1)(2q+1)\). After quotienting by
the first line the remaining module has type \((2,1)\). Of its \(q+1\) lines one leaves a
two-dimensional residue space with \(q+1\) choices and the other \(q\) leave a cyclic
module with one choice. The coefficient is at least \(q^{-12}(q+1)(2q+1)\), proving
\eqref{eq34}. Keeping the leading factor 2 is essential.

\subsection{A variance bound off the marked orbit}\label{sec9.4}

Use either of the orthogonal pieces above, or the whole base if \eqref{eq29} holds. For
every vector \(w\) supported on the base and any real \(x\),
\begin{equation}\label{eq35}
 \|(T^2-x)w\|^2\gg\|w\|^2 .
\end{equation}
Indeed at each mark, in coordinates transported by \(\gamma_v\), use the fixed integral
self-adjoint nonscalar-reduction endomorphism over the unramified extension from
Section~\ref{sec9.2}. It is integral at every lattice of the base orbit, with nonscalar
reduction, since \(H_0\) fixes it. The ambient lattices are extended to the unramified
integers solely for this test.

Apply \eqref{eq4} twice. At least \((1-O(1/q))q^{12}\) paths per base vertex increase the
height from 0 to 2 to 4. The polynomial zero estimate on the residue-field chart works
also for coefficients in an extension, by taking a nonzero component. The unique downward
line for a drop of two is still unique over the extension. Every path from the base to one
of these endpoints in two steps must make both height jumps and therefore has the same
intermediate and source. Its normalized coefficient is \(q^{-6}\). These endpoints are off
the base. Squaring and reversing paths proves \eqref{eq35}, also on the quotient.

Choice of representatives causes no ambiguity because the rational stabilizer fixes the
auxiliary operator after conjugation. Alternatively choose one such operator per orbit of
marks and transport it. This is a one-prime test and puts no conditions on any other prime
or on the sizes of the conjugate coordinates.

On the bounded-moment part, \eqref{eq33} or \eqref{eq29} and \eqref{eq35} imply
\begin{equation}\label{eq36}
 \langle (T^2-x)^2 w,w\rangle\gg (1+x^2)\|w\|^2,\qquad
 \|(T^2-x)^2 w\|\ll(1+x^2)\|w\|.
\end{equation}
For \(|x|\) large use \(\|T^2w\|^2=\langle M_2w,w\rangle\ll\|w\|^2\) in the lower bound.
The upper bound follows from \(M_4\). On \(\mathcal I\) both estimates hold with
\(q^2+x^2\) in place of \(1+x^2\). Indeed \eqref{eq34} gives a variance
\(M_2-M_1^2\ge(1-O(q^{-1}))q^2 I\). Complete the square about \(M_1\), and use \(M_4\) in
the upper bound.

Let \(f\) again denote the pulled-back eigenfunction, \(T^2 f=x f\). Take \(w\) to be the
projection of \(\Pi f\) on one of these pieces. The compression of \((T^2-x)^2\) preserves
the pieces. By self-adjointness on finite paths,
\[
  0=\langle f,(T^2-x)^2w\rangle
   =\langle w,(T^2-x)^2 w\rangle+
             \langle 1_{\mathcal S^c} f,(T^2-x)^2w\rangle .
\]
Only off-orbit vertices at distance at most four from the orbit enter the last pairing.
All pairings are legitimate by the finite denominator bound, including through eight steps
for the squared norms. By \eqref{eq36}, \(\|w\|\ll\|1_{0<d(\cdot,\mathcal S)\le4}f\|\).
Sum the squared inequalities on the at most two pieces. This replaces \eqref{eq9} without
its \(q^{1/2}\) loss.

Summation over the selected primes now proves \eqref{eq16}, in fact with \(L^{-1}\log L\)
instead of \(L^{-1/2}\log L\). The only extra multiplicity in the geometric estimates
comes from the finitely many components per tuple, uniformly bounded by
Section~\ref{sec9.2}. Group identical tuples before applying the separation and
intersection estimates. Use the projected linear embedding \(\mathscr D\) in \eqref{eq19}
and in the ball condition. This completes the trialitarian case of \eqref{eq1} with the
saving \eqref{eq2}.

\section{Arithmetic types and Hecke actions}\label{sec10}

We spell out the scope of the theorem for a fixed arithmetic quotient. The standard
unramified convention is the action of the spherical algebras by the good-place
correspondences, or its restriction to a connected component using the simply connected
correspondences. The argument needs only the even correspondences in the coroot lattice.

For an arithmetic real hyperbolic manifold take the simply connected cover \(G\) of the
absolutely almost simple factor over its field of definition, with the other infinite
factors compact. For \(n\ge4\) there are no complex places, since such a place gives a
noncompact complex group. The absolute types are \(B\) and \(D\).

For \(D_3=A_3\) the vector node is the middle node. Whenever the vector node is fixed by
the diagram action, the automorphisms preserving this node act by projective orthogonal
similitudes on the vector model. They preserve its endomorphism algebra with adjoint
involution, so the algebra and involution descend by the cocycle of the form. This works
also when the vector module itself does not descend.

In \(D_4\) real Lorentz signature has nonsquare discriminant and complex conjugation
interchanges the two spin nodes while fixing the vector node. Thus a nontransitive diagram
action fixes the vector node and a transitive one is precisely the case in
Section~\ref{sec9}. These are the standard classical-group and triality
descriptions~\cite{KMRT}. Cocompactness gives anisotropy by the arithmetic compactness
criterion~\cite{PR}.

\subsection{A geometric formulation}\label{sec10.1}

For \(n\ge4\) we now specify a sufficient geometric hypothesis on the \emph{action} in
place of the congruence realization in Section~\ref{sec1}. Work in the adjoint rational
group \(G_{\mathrm{ad}}(F)\), using elements that preserve the real component, or directly
in the simply connected group modulo its ineffective centre. Let \(\Gamma\) be arithmetic,
commensurable with the image of a fixed congruence group of \(G\). At the selected places
use the even spherical characteristic functions with their usual degree, adjoint and
product rules.

More precisely, for each local Cartan shell \(\xi\) of the simply connected group, the
corresponding sum is over the cosets \(g\Gamma\) in a bi-\(\Gamma\)-invariant set
\(D_\xi\) of rational elements. Each representative acts on functions by inverse
translation. The identity shell is \(\Gamma\). All elements preserve the even type at
\(v\), carry the base vertex into the specified shell and are integral outside \(v\) with
respect to fixed compact opens. The degree is the cardinality of the local shell.

For adjoint elements these conditions use the usual action on the building. In the split
orthogonal model, projective similitudes preserving the base type have even multiplier
valuation and can be rescaled to have unit multiplier. They act on the self-dual lattice
graph and preserve adjacency. In particular \(\Gamma\) fixes the base vertex.

Under this convention \(\Lambda_v=\bigcup_\xi D_\xi\) is a group. Inversion gives the
adjoint shell. All products lie in that union by positivity of coset multiplication and
the spherical product rules. Even if the rules are given as identities of operators on
functions, the coefficients of distinct cosets can be recovered by evaluating at a generic
point. Equality of two translates modulo \(\Gamma\) outside the countable union of proper
fixed sets would force equality of the cosets. The stabilizer of the base lattice inside
\(\Lambda_v\) is exactly \(\Gamma\) by the identity shell. Consequently the map from
\(\Lambda_v/\Gamma\) to vertices is injective. On each even shell it is surjective by the
degree.

\subsection{Passing to the simply connected group}\label{sec10.2}

Here is a verification that the preceding action lifts with the eigenconditions. Put
\(G^+=\operatorname{im}(G(F)\to G_{\mathrm{ad}}(F))\), \(\Gamma^+=\Gamma\cap G^+\), and
\(\Lambda_v^+=\Lambda_v\cap G^+\). The first intersection has finite index in \(\Gamma\)
by commensurability. The second is normal in \(\Lambda_v\) because the central isogeny has
connecting homomorphism into \(H^1(F,Z(G))\) with kernel \(G^+\). Equivalently the cocycle
obtained from a lift over \(\overline F\) is central, so the cocycle classes multiply.

Away from a fixed finite set, \(\Gamma^+\) acts transitively on each even Cartan shell
about the base. Indeed the preimage in \(G(F)\) contains a finite-index subgroup of a
fixed congruence group. Its finite-adelic closure contains an open subgroup of the
defining compact open by strong approximation. To check openness, the closure of a
subgroup of finite index in a dense subgroup has finite index in the compact group, and a
closed subgroup of finite index is open. Thus the closure contains the entire hyperspecial
factor outside a fixed finite set. The action on the finite shell is continuous and the
compact orbit is the entire shell by Section~\ref{sec2}.

In fact \(\Lambda_v^+\) is transitive on the even vertices. Consider two distinct even
neighbours of the same odd vertex. In the star of the odd vertex choose a third line
nonperpendicular to both of their lines. Each perpendicular condition excludes only
\(O_N(q^{m-1})\) choices among \(q^m+O_N(q^{m-1})\). About the third even vertex, both
given vertices now have position \(2e_1\) by \eqref{eq8} and the nonperpendicular
calculation following it. Since \(\Lambda_v\) is transitive, a conjugate of \(\Gamma^+\)
inside \(\Lambda_v^+\) can take one to the other. This proves transitivity by
connectedness of the graph on even vertices with two-step edges. For connectedness,
diagonalize a pair of lattices by the split Cartan decomposition and change one exponent
at a time in a Witt basis.

It follows that \(\Lambda_v^+/\Gamma^+\to\Lambda_v/\Gamma\) is bijective on every even
shell. Representatives can therefore be chosen in \(G^+\), and a \(\Gamma\)-invariant
eigenfunction pulls back to the fixed cover for \(\Gamma^+\) with the very same
eigenvalues.

Taking preimages under the central isogeny gives \eqref{eq15} with the preimage of
\(\Lambda_v^+\) in place of \(\Gamma^{(v)}\). Compact opens away from \(v\) can be pulled
back because the isogeny is finite, and hyperspecial integral models are compatible at the
good places. Transitivity on the other type is unnecessary since each odd vertex is
adjacent to an even one. This gives the measure and path calculations of
Sections~\ref{sec2}--\ref{sec7} and~\ref{sec9} without requiring descent of the
eigenfunction to a coarser quotient. For congruence components the same facts already
follow from Section~\ref{sec4}.

The argument uses the spherical product and degree identities on the full space of
functions in Section~\ref{sec10.1}. Arbitrary commensurator sums on a noncongruence cover
need not satisfy them. An eigenvalue equation for such sums alone would not justify the
passage to \eqref{eq15}.

\section{Unit spectral clusters with prescribed Hecke data}\label{sec11}

Fix a large parameter \(\nu\) and take the spectral interval \([\nu,\nu+1]\) for
\(\sqrt{-\Delta}\). For \(n\ge4\), fix joint eigenvalues for \(T_v^2\) at the good
completely split primes in the intervals used for \eqref{eq17} at \(s=t\) and for
\eqref{eq20}, together with the intervals needed in \eqref{eq17} at the finitely many
\(s'\) in Section~\ref{sec6}. For \(n=3\), fix instead the good even tree eigenvalues in
the intervals of Section~\ref{sec8}, including the tube interval at \(s=t_3\). Use the
same fixed arithmetic realization and exceptional set throughout.

\begin{theorem}\label{thm:cluster}
Let \(E\) be the orthogonal projection onto this joint subspace of the unit cluster. With
\(Q'=Q/(Q-1)\) and \(\delta_n\) as in \eqref{eq2} or \eqref{eq27}, one has
\begin{equation}\label{eq37}
 \|E\|_{2\to Q}^2=\|E\|_{Q'\to Q}\ll_M \nu^{2/Q-2\delta_n}.
\end{equation}
\end{theorem}
\begin{proof}By \(EE^*=E\) and duality,
\(\|E\|_{Q'\to Q}\le \|E\|_{2\to Q}^2\). Conversely,
\(\|Eu\|_2^2=\langle Eu,u\rangle\le\|E\|_{Q'\to Q}\|u\|_{Q'}^2\),
and \(\|E\|_{Q'\to2}=\|E\|_{2\to Q}\).

Take a unit vector \(f\) in the range. The Hecke equations of
Sections~\ref{sec2}--\ref{sec4} and~\ref{sec9} still hold, as do the tree equations in
dimension three. To replace propagation invariance put
\[
     P_h=(-h^2\Delta-1)/(2h),\qquad
     C_h=\int a(u)e^{-iuP_h}\,du ,
\]
with a fixed nonnegative even smooth weight of integral 1 supported sufficiently near 0.
On the cluster \(0\le P_h\le1+h/2\), so \(C_h\ge1/2\) there by the cosine representation.
Write \(f=C_h g\) with \(g\) in the same joint cluster, \(\|g\|_2\le2\). By
Cauchy--Schwarz, for any nonnegative spatial weight \(w\),
\[
           \int w|f|^2\le\int a(u)\int w|e^{-iuP_h}g|^2\,du .
\]
This gives exactly the averaged symbol estimates of Sections~\ref{sec5}--\ref{sec6}, on
\(g\) with a bounded norm cost. First obtain \eqref{eq18} for the full cluster, then
\eqref{eq17} for each specified tube scale. In the multiple-ball argument the tube bound
on \(g\) is now available. With \(s'\) specified in Section~\ref{sec6}, the left side of
\eqref{eq20} for \(f\) is therefore bounded as before.

For the pointwise step, let \(\mu_\omega=\sqrt{\omega^2-m^2/4}\) for \(\omega\) in the
band. On \(\rho/2\le u\le\rho\),
\[
   |\partial_\omega\Phi_{\mu_\omega}(u)|
             \ll_M \rho(\nu\rho)^{-m/2}.
\]
Indeed differentiating the spherical integral inserts the phase logarithm, which divided
by \(u\) is uniformly smooth. Apply the same stationary phase estimate as in
Section~\ref{sec6}. Consequently the spherical mean of \(f\) differs from
\(\Phi_{\mu_\nu}(u) f(x)\) by \(O_M(\rho^{1-m/2})\) at \(x\). This difference is
evaluation of a vector in the unit cluster of \(L^2\) norm \(O_M(\rho(\nu\rho)^{-m/2})\),
so the stated bound follows from the universal unit cluster sup estimate~\cite{S}.

Its squared integral with radial volume on that interval is \(O_M(\rho^3)\). Combining the
spherical mean lower bound with \eqref{eq20} for \(f\) now gives
\[
   \nu^{-m}|f(x)|^2 \ll_M
   \rho^{-1}\int_{B(x,\rho)}|f|^2+\rho^2
      \ll_M L^{-1/2}\log L ,
\]
since \(\rho^2=L^{-E_i}\). In dimension three the radial \(B\) of Section~\ref{sec8} is
boundedly invertible on this band, since the support of its time weight is sufficiently
short. Apply the row estimate to \(B^{-1}f\) in place of \(\phi\), using the same Hecke
eigenvalue.

Finally \(\|(-h^2\Delta-1)f\|_2=O(h)\). This suffices in \eqref{eq22}. In \eqref{eq24} the
additional term divided by \(h\) is \(B_{Ij}(-h^2\Delta-1)f/h\). Its square sum is bounded
by the same overlap computation and its individual norm by \eqref{eq17} applied to the
bounded vector \((-h^2\Delta-1)f/h\) in the same joint subspace. The terms eliminated on
the right by the equation there now cost \(O(h\theta^{-1})\) per box, which fits the
stated remainder. This proves \eqref{eq37}.

\end{proof}

\paragraph{Removing the identity coefficient.} For a nonzero joint subspace in dimension
\(n\ge4\) let \(\mathcal A=\mathcal T_L\) be the signed amplifier of Section~\ref{sec2} on
one of the specified intervals, with \(P\) primes, and \(\alpha\) its eigenvalue on \(E\),
\(|\alpha|\ge P/6\). If \(d_{\mathcal A}\) is the identity coefficient in \(\mathcal
A^*\mathcal A\), then \(d_{\mathcal A}=O_N(P)\).

Distinct primes give zero identity contribution. At one prime all return counts up to the
eighth moment of \(T\) are bounded after normalization by the argument of \eqref{eq32}
with \(e_1\) minuscule, \(\rho(e_1)=m/2\), and \(|W e_1|\le N\). For the geometric
realization of Section~\ref{sec10.1} distinct primes cannot cancel to the identity either,
since each nonidentity term has a nonzero local position at its own prime and is integral
at the other. Thus the signed sum with the identity correspondence removed satisfies
\begin{equation}\label{eq38}
 \left\|\frac{\mathcal A^* E\mathcal A-d_{\mathcal A}E}{|\alpha|^2}
                      \right\|_{Q'\to Q}
        \le (1+O_N(P^{-1}))\|E\|_{Q'\to Q}.
\end{equation}
Here the operator in the norm is a scalar multiple of \(E\) since the summands are
self-adjoint and act by scalars on its range. In dimension three use \(\mathcal A=A_L\) of
Section~\ref{sec8}. The same assertion follows from the tree calculation with \(P/3\).
This is a consequence of the critical estimate for the joint cluster. It does not imply an
estimate with the Hecke conditions removed from the projector, or one for a kernel summed
in absolute value.

\section*{Scope of the computational checks}
\addcontentsline{toc}{section}{Scope of the computational checks}
The companion program checks the exponent identities and inequalities
for \(3\le n\le20\) by exact arithmetic, with the large denominators
represented by their coefficients and exponents. It also tests the
incidence Gram matrix, the two-step coefficients and the amplifier
polynomials on finite examples. In the split five-dimensional lattice
at \(q=3\), it enumerates all \(1{,}600\) two-step walks and tests
equality of endpoints by pairings. There are \(1{,}080\) straight
endpoints, \(120\) plane endpoints and the starting vertex. For the
square of the last coordinate as test form, the signed counts in
\eqref{eq7} are \(-1\) and \(2\).
The remaining checks include the three-dimensional parameter choices,
the root inequalities for the four moments, sample shell probabilities
and the flag count for \(q=3,5\). The general lattice argument,
the transfer to the arithmetic quotient, uniform good reduction and
the microlocal estimates are proved analytically.

\section*{AI Disclosure}
\addcontentsline{toc}{section}{AI Disclosure}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\clearpage
\pdfbookmark[1]{References}{references}

\end{document}